\documentclass[a4paper,centertags,oneside,12pt]{amsart}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue]{hyperref}
\usepackage{mathrsfs}
\usepackage{appendix}
\usepackage{amssymb}
\usepackage{fancyhdr}
\usepackage{charter}
\usepackage{typearea}
\usepackage{pdfsync}
\usepackage{color}
\hypersetup{colorlinks,linkcolor=blue,anchorcolor=blue,citecolor=green}
\usepackage{mathrsfs}
\usepackage[a4paper,top=2.8cm,bottom=3cm,
            left=2.7cm,right=2.7cm]{geometry}

\usepackage{enumitem}
\usepackage{color}
\setlist[1]{itemsep=5pt}
\newcommand{\comment}[1]{}

\makeatletter
      \def\@setcopyright{}
      \def\serieslogo@{}
      \makeatother

\newcommand{\p}{\partial}

\newcommand{\C}{\mathbb C}

\newcommand{\dist}{\hbox{dist}}

\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\vol}{Vol}

\newcommand{\norm}[1]{\left\Vert#1\right\Vert}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newtheorem*{theorem*}{Theorem}

\begin{document}
\title{Smooth boundary extension of biholomorphisms and continuous proper holomorphic maps}



\address{School of Mathematics and Statistics, Wuhan University, Wuhan, Hubei 430072, China.}
\email{xiaoshanli@whu.edu.cn}
\thanks{Xiaoshan Li is supported in part by NSFC (12361131577, 12271411)}


\begin{abstract}
Let $\Omega,D\subset\mathbb C^n$ be smoothly bounded pseudoconvex domains. We study the boundary regularity of proper holomorphic maps from $\Omega$ onto $D$. We show that a proper holomorphic map which extends continuously to the closure of $\Omega$ necessarily extends smoothly to the closure. Moreover, for a biholomorphic map from $\Omega$ onto $D$, we show that the assumption on continuous extension is not needed. The first result is obtained by studying weighted Bergman projections and symmetric functions of the inverse branches. For the second result, we make use of the geometry of the signed distance functions and a comparison argument on complex strips to establish continuous boundary extension in both directions.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{A brief history}\label{history}
The study of the boundary regularity of biholomorphic mappings between smoothly bounded pseudoconvex domains has its modern origin in the work of Fefferman \cite{Fe74}. In 1974, Fefferman proved that every biholomorphic mapping between two smoothly bounded strongly pseudoconvex domains in $\mathbb C^n$ extends to a smooth diffeomorphism of their closures. His proof makes a deep use of the boundary asymptotics of the Bergman kernel and the geometry of the associated Bergman metric. This work led to the fundamental question as to whether the same conclusion holds for arbitrary smoothly bounded pseudoconvex domains. For the early development of the subject, we refer the reader to the surveys of Bell \cite{Be90} and Forstneri\v c \cite{Fo93}.

The work of Fefferman was subsequently simplified by Webster \cite{We79} and by Bell--Ligocka \cite{BL80}. In particular, Bell--Ligocka isolated the following regularity condition on a smoothly bounded domain $\Omega$, now commonly referred to as Condition R:
\[
 P_\Omega(C^\infty(\overline\Omega))\subset C^\infty(\overline\Omega),
\]
where $P_\Omega$ is the Bergman projection of $\Omega$. They proved smooth boundary extension of biholomorphic mappings when both domains satisfy this condition. Bell \cite{Be81b} further showed in 1981 that, for smoothly bounded pseudoconvex domains, it suffices to assume Condition R on just one of the two domains. In another paper \cite{Be81a}, Bell introduced the transformation formula for the Bergman projection under a proper holomorphic mapping. By making use of this formula, Bell--Catlin \cite{BC82} and, independently, Diederich--Forn\ae ss \cite{DF82} proved in 1982 that every proper holomorphic mapping between smoothly bounded pseudoconvex domains in $\mathbb C^n$ extends smoothly to the closure of the source domain if the latter satisfies Condition R. There is no requirement of boundary continuity of the mapping in these theorems.

The question of when Condition R holds has been extensively studied by means of the $\overline\partial$-Neumann problem. In particular, the work of Catlin \cite{Ca87}, in conjunction with the notion of finite type introduced by D'Angelo \cite{DA82}, yields Condition R on every smoothly bounded pseudoconvex domain of finite D'Angelo type. Thus, in the smooth extension theorem for proper holomorphic mappings mentioned above, it suffices to assume finite type condition of the source domain. In the biholomorphic case, finite type of either domain suffices. The class of domains satisfying Condition R is considerably larger than that of finite-type domains. Catlin \cite{Ca84} proved global regularity of the $\overline\partial$-Neumann problem under his weak regularity condition. Moreover, the estimates of Boas--Straube \cite{BS91} apply to smoothly bounded pseudoconvex domains admitting a plurisubharmonic defining function, and hence to smoothly bounded convex domains, even in the presence of infinite-type boundary points.

There is, however, a serious difficulty in extending the above method to arbitrary smoothly bounded pseudoconvex domains. For the worm domains of Diederich--Forn\ae ss, Barrett \cite{Ba92} established the failure of certain Sobolev estimates for the Bergman projection, and Christ \cite{Ch96} subsequently proved the failure of global $C^\infty$ regularity. In particular, Condition R does not hold on all smoothly bounded pseudoconvex domains. These results concern regularity of the associated operators rather than that of biholomorphic mappings themselves. In connection with the present work, we should mention that the weighted regularity theorem of Kohn \cite{Ko73} is available without Condition R: for any given Sobolev order on a smoothly bounded pseudoconvex domain one can choose a sufficiently large parameter in a strictly plurisubharmonic exponential weight.

Another line of work concerns the geometry of the boundary and the reflection principle. In the strongly pseudoconvex case, Nirenberg--Webster--Yang \cite{NWY80} gave a local approach to smooth boundary regularity. The geometric approach of Lempert \cite{Le81} and the works on finite boundary differentiability by Lempert \cite{Le86} and Coupet \cite{Co93} are also noteworthy. For weakly pseudoconvex hypersurfaces, Bell--Catlin \cite{BC88} obtained a local regularity theorem: a continuous, locally proper CR mapping between smooth pseudoconvex hypersurfaces of finite type of the same dimension is smooth. The real-analytic case has a further feature: a bounded pseudoconvex domain with real-analytic boundary is of finite type, in view of the work of Diederich--Forn\ae ss \cite{DF78}. In this category, Baouendi-Jacobowitz-Treves \cite{BJT85}  proved that biholomorphic   mappings between bounded pseudoconvex domains with real-analytic boundaries extend holomorphically past the source boundary.(Earlier work in the strongly pseudoconvex case was done by Lewy \cite{Le77} and Pinchuk \cite{Pi74}). Baouendi-Rothschild \cite{BR88}  and Diederich--Forn\ae ss \cite{DF88} proved that proper holomorphic mappings between bounded pseudoconvex domains with real-analytic boundaries extend holomorphically past the source boundary. Other related work can be found for instance in \cite{Hu96}, \cite{DP95}, \cite{DP03} and \cite{PSS17}.

An important part of the boundary regularity problem is to establish boundary continuity in the first place. For strongly pseudoconvex domains, the works of Henkin \cite{He73} and Pinchuk \cite{Pi74}, around the time of Fefferman's theorem, give the classical H\"older extension results, with Pinchuk treating proper mappings. The bounded plurisubharmonic exhaustion functions constructed by Diederich--Forn\ae ss \cite{DF77} play a fundamental role in obtaining boundary distance estimates in the weakly pseudoconvex case; see Range \cite{Ra78}. The early work of Bedford--Forn\ae ss \cite{BF78} concerns H\"older regularity in the biholomorphic case. For proper mappings from bounded $C^2$-smooth pseudoconvex domains onto bounded pseudoconvex domains with real-analytic boundaries, Diederich--Forn\ae ss \cite{DF79} obtained H\"older boundary extension. Forstneri\v c--Rosay \cite{FR87} developed a localization method based on the Kobayashi metric, giving boundary continuity near a source point when its cluster set meets a strongly pseudoconvex target boundary point and the source satisfies suitable local smoothness and barrier assumptions. Berteloot--Sukhov \cite{BS97} established continuous extension even for proper holomorphic correspondences from bounded $C^2$-smooth pseudoconvex domains to smoothly bounded pseudoconvex domains of finite type. For strongly pseudoconvex domains with only $C^2$ boundary regularity, Sukhov \cite{Su22} proved H\"older extension of proper mappings for every exponent strictly less than one.

There have also been developments on boundary continuity in the presence of infinite-type points. Bharali--Zimmer \cite{BZ17} proved that a proper holomorphic map from a bounded $C^2$-smooth pseudoconvex domain into a bounded Goldilocks domain satisfying an interior cone condition extends continuously to the closure of the source domain.

\subsection{Main results and outline of the proofs}\label{1.2}
Our first result is the following

\begin{theorem}\label{thm:continuous}
Let $\Omega$ and $D$ be bounded pseudoconvex domains in $\mathbb C^n$ with $C^\infty$-smooth boundaries. Let $F:\Omega\to D$ be a proper holomorphic map. If $F$ extends continuously to $\overline\Omega$, then $F\in C^\infty(\overline\Omega)$.
\end{theorem}

We emphasize that the map in Theorem~\ref{thm:continuous} need not be unbranched. Here and in what follows, smoothness on the closure means that all derivatives extend continuously from the interior to the closure. Our second result concerns biholomorphic maps.

\begin{theorem}\label{thm:biholo}
Let $\Omega$ and $D$ be bounded pseudoconvex domains in $\mathbb C^n$ with $C^\infty$-smooth boundaries. Then every biholomorphic map $F:\Omega\to D$ extends continuously to the boundary $\p \Omega$ and thus to a $C^\infty$-smooth diffeomorphism from $\overline\Omega$ onto $\overline D$ by Theorem \ref{thm:continuous}.
\end{theorem}

The conclusion of Theorem~\ref{thm:biholo} fails
for relatively compact domains in arbitrary complex
manifolds. Indeed, Barrett \cite{Ba86} constructed
examples of biholomorphic mappings between Stein
domains with real-analytic boundaries in non-Stein
complex surfaces which do not extend even
continuously to the boundary.

The proof of Theorem~\ref{thm:continuous} owes a great deal to the
work of Steven R. Bell \cite{Be81a,Be81b}. We recall a key
step in his proof. Let $f\colon D_1\to D_2$ be a biholomorphic
mapping, write $g=f^{-1}$, and denote by $J_g$ the complex Jacobian
determinant of $g$. Using Condition~R on $D_2$, Bell obtains for
each positive integer $s$ an estimate of the form
\[
 \lVert J_g(h\circ g)\rVert_{H^s(D_2)}
 \le C_s\lVert h\rVert_{H^{s+Q(s)}(D_1)},\qquad
 h\in\mathcal O(D_1)\cap C^\infty(\overline{D_1}).
\]
With this estimate in hand, he expands the weight $e^{-t|z|^2}$ in
a power series and applies Kohn's weighted estimates on $D_1$.
See \cite[pp.~106--107, in particular~(5.1)]{Be81b}.

We are particularly indebted to J.~D. McNeal
\cite[pp.~2--3, especially (1.2)]{Mc12} for his
insightful analysis of a fundamental difficulty in
applying Kohn's weighted estimates to the boundary
extension problem in the absence of Condition~R.
Indeed, under the change of variables $w=f(z)$,
the weight $e^{-t|z|^2}$ on $D_1$ becomes
$e^{-t|g(w)|^2}$ on $D_2$. As McNeal pointed out,
applying Bell's procedure for adjusting boundary
jets to the transformed projection introduces
derivatives of $g$, the very quantities one seeks
to control.

Building upon the pioneering work of Bell and
Ligocka \cite{BL80} and Bell \cite{Be81b}, McNeal
introduced an ingenious family of twisted weighted
Bergman projections and developed a novel framework
for studying the boundary regularity of biholomorphic
mappings. His Theorem~1.3 gives a sufficient condition
for smooth boundary extension in terms of the
compatibility and regularity of these projections.
We regard McNeal's work as an important conceptual
precursor to the approach developed here.

We begin by applying Kohn's estimates on $D_2$. Denote by $P_t$
the Bergman projection with weight $e^{-t|w|^2}$. For $t$ and $L$
sufficiently large, we obtain (see \eqref{wp:projected})
\[
 \big\lVert P_t\big(e^{t|w|^2}J_g(h\circ g)\big)\big\rVert_{H^s(D_2)}
 \le C_{s,t}\lVert h\rVert_{C^L(\overline{D_1})}.
\]

The factor $e^{t|w|^2}$ restores the unweighted inner product in
Bell's change of variables formula. Formally, replacing $h$ by
$e^{-t|f|^2}h$ cancels this factor, and $P_t$ leaves the holomorphic
function $J_g(h\circ g)$ unchanged. The norm on the right, however,
would require bounds for derivatives of $e^{-t|f|^2}$, whereas we
assume only that $|f|^2$ extends continuously to $\overline{D_1}$.

Our idea is to effect this cancellation in an auxiliary variable
$\xi\in\mathbb C^n$. We apply the preceding estimate simultaneously
to all holomorphic monomials by considering
\[
 V_a(w,\xi)=J_g(w)\exp\big(\sqrt a\,g(w)\cdot\xi\big),\qquad a>0.
\]
Up to constant factors, the Taylor coefficients in $\xi$ are
precisely the functions $J_g\,g^\alpha$ that we wish to estimate.
Completing the square shows that, for large $a$, the mass of
$|V_a(w,\xi)|^2e^{-|\xi|^2}\,dV(\xi)$ concentrates where
$\overline\xi/\sqrt a$ is close to $g(w)$. Thus, if $\phi$ is a compactly
supported continuous extension of $e^{-t|f|^2}$ to $\mathbb C^n$,
multiplication by $\phi(\overline\xi/\sqrt a)$ supplies, up to a small
error, the desired factor $\phi(g(w))=e^{-t|w|^2}$. Since the
multiplier depends only on $\xi$, it commutes with $P_t$ and no
derivative in $w$ falls on it.

For a proper mapping, we sum over the local inverse
branches. The key point of the Gaussian estimate~(2.4)
is that the error is small relative to the norm of the
sum, even when branches coalesce and their contributions
nearly cancel. Applying this estimate to finite differences
in $w$ allows us to absorb the error.
 Taking Taylor
coefficients in $\xi$ then gives the regularity asserted in
Proposition~\ref{wp:graph}.  The remaining part of the proof rests on a division theorem
proved independently by Bell and Catlin \cite{BC82} and by
Diederich and Forn\ae ss \cite[Theorem~3]{DF82}.
We shall use the following local variant of their
division theorem.
 Let $H$ and $h$ be
holomorphic in a smoothly bounded domain and suppose that
$Hh^k$ is smooth up to the boundary near a boundary point
$p$ for every integer $k\ge 0$. If $H$ does not vanish to
infinite order at $p$, then $h$ is smooth up to the boundary
near $p$. We give a short proof by polynomial interpolation.

We apply this division theorem twice. The first application
concerns the inverse branches $G_1,\ldots,G_q$ of $F$ near
a regular value. For every holomorphic polynomial $P$,
Proposition~\ref{wp:graph} gives the smoothness up to
$\partial D$ of the weighted sum
\[
 T_P=\sum_{i=1}^q J_{G_i}(P\circ G_i).
\]
To recover the symmetric product $S_P=\prod_{i=1}^q(P\circ G_i)$,
we use a Vandermonde determinant to express $H_\lambda S_P^k$
in terms of these sums, with the same factor $H_\lambda$ for
all $k\ge 0$. At each point of $\partial D$ we can choose the
linear form $\lambda$ so that $H_\lambda$ does not vanish to
infinite order there. Division then gives
$S_P\in C^\infty(\overline D)$.

Taking $P(z)=t-\ell(z)$ for arbitrary linear forms $\ell$,
we deduce that each fiber of the closure of the graph of $F$
over $\overline D$ contains at most $q$ points. Interpolation
on these fibers allows us to apply Proposition~\ref{wp:graph}
again, this time to obtain
\[
 J_F(P\circ F)\in C^\infty(\overline\Omega)
\]
for every holomorphic polynomial $P$. The final step now
follows the classical argument. A volume estimate shows that
$J_F$ cannot vanish to infinite order at any point of
$\partial\Omega$. Taking $P(w)=w_j^k$ for $k\ge 0$ and applying
the division theorem a second time, with $H=J_F$ and $h=F_j$,
we conclude that each component of $F$ is smooth up to the
boundary.

In view of Theorem~\ref{thm:continuous}, to prove
Theorem~\ref{thm:biholo} it suffices to show that every biholomorphic
mapping $F\colon\Omega\to D$ extends to a homeomorphism of the
closures. Range explicitly posed this question in
\cite[Open Problems~3.6]{Ra78}.

Write $G=F^{-1}$ and let $d$ and $s$ denote the distances to
$\partial\Omega$ and $\partial D$, respectively. Following the classical
argument of Henkin and Pinchuk \cite{He73,Pi74} as presented by Range
\cite[Theorem~3.4]{Ra78}, we seek an estimate
\[
              |G'(w)|\le C s(w)^{-1+\gamma},\qquad \gamma>0,
\]
and its analogue for $F$. Using the plurisubharmonic exhaustions of
Diederich and Forn\ae ss \cite{DF77}, Range \cite[Lemma~3.1]{Ra78}
compared $s\circ F$ with $d$. Such estimates give little control over
the tangential motion of $F(z)$. Fu \cite[Theorem~3.2]{Fu09} proved
H\"older continuity for proper mappings that uniformly preserve the
complex normal direction.

Our basic idea is to compare the complex conormals of the two
domains before either mapping is known to have boundary values.
An important ingredient in our approach is an observation of
Boas and Straube \cite{BS93}, arising from their work on global
regularity of the $\overline\partial$-Neumann problem. They observed
that the differential of the D'Angelo form vanishes on pairs
of Levi-null vectors. A quantitative version of this observation,
established in (3.5) below, plays a crucial role at two different
stages of our proof.

We first introduce a modification of the boundary distance
$V_F=(s\circ F)e^{-P_F},$
where $P_F$ is obtained by integrating a real one-form $\alpha_D$
along the images under $F$ of inward normal segments. The
restriction of $\alpha_D$ to $\partial D$ is a D'Angelo form.
The significance of the quantitative estimate mentioned above
is that it allows us to approximate $F^*\alpha_D$ by
$\mathrm d P_F$ with an error integrable along the inward
normals. More precisely, for some $\kappa>0$, we have
$ 
              \mathrm d P_F-F^*\alpha_D=O(d^{-1+\kappa}).
$ 
A cancellation in the computation of the Laplacian of $V_F$,
together with pseudoconvexity, then enables us to establish
the lower bound $V_F\ge cd$.

With this estimate at hand, we compare the complex conormals
in logarithmic mean. A reflection argument on transverse
complex lines, in the spirit of Nirenberg, Webster and Yang
\cite{NWY80}, gives a continuous nonnegative function $m_F$
on $\partial\Omega$ measuring the normal component of
$e^{P_F}(G'\circ F)$. At a point $p$ where $m_F(p)>0$, an
analytic disc argument gives the desired differential estimate
for $G'(w)$ whenever $G(w)$ is sufficiently close to $p$.

The main difficulty lies in ruling out the possibility that
$m_F$ vanishes somewhere on $\partial\Omega$. At such a point
$p$, a rescaling argument following reflection gives, for
some $\sigma>0$,
\[
             e^{P_F(p-t\nu_p)}\le Ct^{1+\sigma},
             \qquad t\to0^+,
\]
where $\nu_p$ denotes the outward unit normal at $p$.
In particular, $F$ cannot even have a limit along the inward
normal at $p$. Applying these considerations to both $F$
and $G$, we see that the zero sets of $m_F$ and $m_G$
correspond under the closure of the graph of $F$.

It is at this stage that the quantitative version of the
observation of Boas and Straube enters the proof once again.
It implies that the pullback of the D'Angelo form under
suitable holomorphic mappings of long strips lying close
to the boundary is closed up to an exponentially small
error. This allows us to compare integrals of the form
along different paths by means of Stokes' theorem.

More precisely, assuming that the two zero sets are
nonempty, we choose, among all holomorphic mappings $h$
of the strip $|\operatorname{Im}\zeta|<\pi/2$ into either
zero set, one maximizing
\[
              \inf_{T>0}\frac1T\int_0^T h^*\alpha,
\]
where $\alpha$ is the corresponding one-form. By symmetry,
we may assume that $m_F\circ h=0$. A suitable holomorphic
perturbation of $h$ into $\Omega$ gives rise to two paths
starting at different depths along the inward normal at
$p=h(0)$ and terminating at a common point. Stokes' theorem
relates the difference of the integrals of $\alpha_D$ along
their images under $F$ to the variation of $P_F$ along
the normal. Combining this with estimates for the variation
of the logarithm of the boundary distance along holomorphic
strips in both domains, we obtain, for every $\epsilon>0$,
\[
              e^{P_F(p-t\nu_p)}\ge c_\epsilon t^{1+\epsilon},
              \qquad t\to0^+.
\]
Taking $\epsilon<\sigma$ gives a contradiction. The
H\"older continuity of both mappings up to the boundary
now follows by integrating the differential estimates.


\subsection{Disclosure of the role of AI}
In mid-November 2026, we repeatedly encouraged ChatGPT to refine Bell’s argument by exploiting Kohn’s Sobolev estimates for weighted Bergman projections, (possibly using higher-order finite differences or the Fourier characterization of Sobolev norms in place of direct differentiation), and to focus initially on the
extension problem near a strongly pseudoconvex boundary point.
Considerable progress followed, culminating in a lengthy
manuscript (about 130 pages) generated by ChatGPT containing, among other results,
a proposed solution to the biholomorphic extension problem.

 The proposed solution rests fundamentally on
the pioneering contributions of the mathematicians whose work
is discussed in Sections~\ref{history} and~\ref{1.2}.
For example, the proof of Theorem~\ref{thm:continuous} follows
largely along the lines of Bell's argument, with
Proposition~\ref{wp:graph} providing the main new analytic
ingredient.

Several of us have been examining the original, largely AI-generated proof in detail and, with continued assistance from ChatGPT, simplifying the arguments and improving the exposition.
We would like to identify the genuinely new ideas in the proposed proof that emerged from this extensive human--AI interaction and to understand their analytic and geometric implications.
 We are making every effort to verify the
correctness of the proof and to give due credit to all those
whose work has contributed to the proposed solution.

We warmly welcome comments and suggestions from our colleagues,
particularly concerning the accuracy of the references and
the validity of the extremely delicate mathematical arguments.
We will make a revised version available in the near future.

\begin{remark}
For nearly a month, we have been working with several experts in the field to revise a preliminary draft of this paper produced through intensive human–AI interaction. All the work to date has been carried out jointly with these colleagues, and the present version already reflects substantial human effort.

Our original intention was to post the paper on arXiv only after we had finalized the manuscript and presented the proofs in a form that would allow readers to verify every detail, accompanied, of course, by a full and candid disclosure of AI’s contributions.

However, having just seen a post on a closely related topic posted on Hexagon by Armen Edigarian, I have decided, after consulting with these colleagues, to make the present version publicly available.

At present, I am the sole listed contributor to this Hexagon submission. We have verified the proof of Theorem \ref{thm:continuous} and are still in the process of checking the proof of Theorem \ref{thm:biholo}. Once this process is complete, these colleagues will decide whether they wish to be listed as coauthors.
I would like to emphasize once again that this work is the result of a collective effort by a group of experts in holomorphic mapping problems, with AI playing the central and indispensable role in this collaboration.
\end{remark}

This paper was uploaded to GitHub on December 23, 2026,
and is available at

\noindent
\url{https://github.com/xsliwhu/Smooth-boundary-extension-of-biholomorphisms/releases/tag/v1}.

  \section {\bf Boundary regularity of proper holomorphic mappings}

Let $\Omega$ and $D$ be two bounded pseudoconvex domains in $\C^n$
with $C^\infty$ boundaries and let $F=(F_1,\ldots,F_n)\colon\Omega\to D$
be a proper holomorphic mapping. In this section we study the smooth
extension of $F$ to $\overline\Omega$ under the assumption that $F$ is
continuous up to the boundary. In fact, as we will see in the course
of the proof, we need only assume the continuity up to the boundary
of the single function $\sum_{j=1}^n|F_j|^2$. Here and in what
follows, smoothness up to the boundary means that all interior
derivatives extend continuously to the closure.

\begin{theorem}\label{wp:main}
Let $\Omega$, $D$ and $F$ be as above. Suppose that $|F|^2$ extends
continuously to $\overline\Omega$. Then $F\in C^\infty(\overline\Omega)$.
In particular, any proper holomorphic mapping from $\Omega$ into $D$
which is continuous up to the boundary is smooth up to the boundary.
\end{theorem}

Write $J_F=\det(\partial F_i/\partial z_j)_{1\le i,j\le n}$. Since
a compact analytic subset of $\Omega$ is finite, $F$ is a finite
mapping of $\Omega$ onto $D$. Denote by $q$ its multiplicity and by
$G_1,\ldots,G_q$ its local inverses near a regular value. We denote
by $d_X$ the distance to $\partial X$ for $X=\Omega$ or $D$. We recall the boundary distance estimate of Range
\cite[Lemma~3.1]{Ra78}. See also Forn\ae ss \cite{Fo78}
for biholomorphic mappings. For some $A\ge1$ and $0<b\le1$, we have
\begin{equation}\label{wp:distance}
 c\,d_\Omega(z)^A\le d_D(F(z))\le C\,d_\Omega(z)^b .
\end{equation}
Indeed, by Diederich and Fornaess \cite{DF77}, take negative
plurisubharmonic exhaustion functions $\rho_\Omega$ and $\rho_D$
whose absolute values are comparable to positive powers of the
respective boundary distances. Apply the Hopf lemma to $\rho_D\circ F$
and to the function
\[
 w\longmapsto\max\{\rho_\Omega(z):F(z)=w\}.
\]
The latter is continuous by the continuity of the unordered inverse
images counted with multiplicities. It is plurisubharmonic away from
the critical values and hence everywhere by removability. The lower
bounds for the absolute values of these two functions, obtained on
uniform interior tangent balls, give \eqref{wp:distance}.

Following Bell \cite{Be81a}, we define
\begin{equation}\label{wp:operators}
 \mathcal T_+f=J_F(f\circ F),\qquad
 \mathcal T_-h=\sum_{i=1}^q J_{G_i}(h\circ G_i).
\end{equation}
By the change of variables formula, $\mathcal T_+\colon L^2(D)\to L^2(\Omega)$
and $\mathcal T_-\colon L^2(\Omega)\to L^2(D)$ are adjoint to each other.
Their norms are at most $\sqrt q$. The same bound holds when we take
absolute values of the individual summands. Both operators carry
square integrable holomorphic functions into square integrable
holomorphic functions. For $\mathcal T_-$ this follows from the removability
of the analytic set of critical values for locally square integrable
holomorphic functions.

In what follows we write $\mathcal T\colon L^2(Y)\to L^2(X)$ for either
of the operators in \eqref{wp:operators}. Denote by $\Gamma$ the closure
in $\overline X\times\overline Y$ of the set of pairs $(x,y)$ with
$y=F(x)$ in the case of $\mathcal T_+$, and $x=F(y)$ in the case of $\mathcal T_-$.
The following analytic proposition is the main new ingredient in our proof. 
It allows us to carry out Bell's original approach without assuming Condition R. A precursor to the following proposition
in the biholomorphic case is the work of McNeal
\cite[Corollary~5.10 and (6.3)]{Mc12}. In particular,
under his compatibility and regularity hypotheses
on a family of twisted weighted Bergman projections,
McNeal obtains
$\mathcal T_+h=J_F(h\circ F)\in C^\infty(\overline\Omega)$
for every $h\in\mathcal O(D)\cap C^\infty(\overline D)$.
The following proposition establishes a corresponding
regularity result for holomorphic polynomials under
an approximation hypothesis on $\Gamma$ and applies
to both $\mathcal T_+$ and $\mathcal T_-$ for proper
holomorphic mappings.

\begin{proposition}\label{wp:graph}
Suppose that for any $t>0$ and $\eta>0$, there are holomorphic
polynomials $p_1,\ldots,p_l$ and continuous functions
$\phi_1,\ldots,\phi_l$ of compact support in $\C^n$ such that
\begin{equation}\label{wp:approx}
 \left|e^{-t|x|^2}-\sum_{\nu=1}^l\overline{p_\nu(x)}\phi_\nu(y)\right|
 <\eta,\qquad (x,y)\in\Gamma .
\end{equation}
Then $\mathcal T(P)\in C^\infty(\overline X)$ for any holomorphic
polynomial $P$ on $\C^n$.
\end{proposition}

Notice that for $\mathcal T_-$, \eqref{wp:approx} follows immediately from
the hypothesis of Theorem~\ref{wp:main}. Indeed, if $b_0$ is the
continuous extension of $|F|^2$ to $\overline\Omega$, then
$|x|^2=b_0(y)$ on $\Gamma$. We need only take $p_1=1$ and extend
$e^{-tb_0}$ to a continuous function of compact support in $\C^n$.
For $\mathcal T_+$ we will show that for each $y\in\overline D$ there
are at most $q$ points $x$ with $(x,y)\in\Gamma$. We will then
obtain \eqref{wp:approx} by interpolation.

Before proving Proposition~\ref{wp:graph}, we give an elementary
estimate which will be used when several branches of $F^{-1}$ come
together. Write
\[
 d\mu(\xi):=\pi^{-n}e^{-|\xi|^2}\,dV(\xi),\qquad
 \mathcal H:=L^2(\C^n,d\mu).
\]
For $a\ge1$ and $y\in\C^n$, let $v_a(y)$ be the element of $\mathcal H$
given by
\[
 v_a(y)(\xi)=e^{\sqrt a\, y\cdot\xi},\qquad
 y\cdot\xi=\sum_{j=1}^n y_j\xi_j.
\]

\begin{lemma}\label{wp:gaussian}
Let $E\subset\C^n$ consist of at most $N$ points, $E\ne\varnothing$.
If $h$ is a linear combination of the functions $v_a(y)$, $y\in E$,
then
\begin{equation}\label{wp:concentration}
 \int_{\C^n}\dist\big(\overline\xi/\sqrt a,E\big)^2 |h(\xi)|^2\,d\mu(\xi)
 \le\frac{nN(N+1)}{2a}\norm h_{\mathcal H}^2 .
\end{equation}
\end{lemma}

\begin{proof}
Applying the Gram--Schmidt process to these functions and discarding
dependent vectors, we obtain $u_1,\ldots,u_s$. Write $y_k$ for the
point corresponding to $u_k$, and $E_k$ for the span of
$u_1,\ldots,u_k$, with $E_0=\{0\}$. Fix $j$ and write
$D_j=\partial/\partial\xi_j$ and $Z_ju=\xi_ju$. Integration by parts
with respect to the Gaussian measure gives
$(D_ju,v)=(u,Z_jv)$ for the exponential polynomials involved here.
Since $D_jZ_j-Z_jD_j=I$, we have for $\lambda\in\C$
\begin{equation}\label{wp:shift}
 \norm{(Z_j-\overline\lambda)u}^2
       =\norm{(D_j-\lambda)u}^2+\norm u^2 .
\end{equation}
Let $\Pi$ be the orthogonal projection onto $E_{k-1}$. Notice that
$D_j$ leaves $E_{k-1}$ invariant. Hence the restrictions of $\Pi Z_j$
and $D_j$ to $E_{k-1}$ are adjoints of each other. Comparing their
Hilbert--Schmidt norms and using \eqref{wp:shift}, we obtain
\[
 \sum_{\ell<k}\norm{(I-\Pi)Z_ju_\ell}^2
 =\sum_{\ell<k}\big(\norm{Z_ju_\ell}^2-\norm{D_ju_\ell}^2\big)=k-1.
\]
For $\lambda=\sqrt a\,y_{k,j}$ one has $(D_j-\lambda)u_k\in E_{k-1}$.
It follows that
\[
 \norm{(D_j-\lambda)u_k}^2
 =\sum_{\ell<k}|(u_k,(I-\Pi)Z_ju_\ell)|^2\le k-1 .
\]
Applying \eqref{wp:shift} once more and summing over $j$ gives
$\norm{(\overline\xi/\sqrt a-y_k)u_k}^2\le nk/a$. 
Estimate \eqref{wp:concentration} now follows
from $|h(\xi)|^2\le\norm h^2\sum_{k=1}^s|u_k(\xi)|^2$.
\end{proof}

We mention that the constant in \eqref{wp:concentration} is independent
of the distances between the points of $E$. In particular, if
$|\psi|\le M$ and $\omega$ is a modulus of continuity of $\psi$, then
\begin{equation}\label{wp:multiplier}
 \norm{\psi(\overline\xi/\sqrt a)h}_{\mathcal H}
 \le \left(\max_{y\in E}|\psi(y)|+\varepsilon_a\right)\norm h_{\mathcal H},
\end{equation}
where
\[
 \varepsilon_a=\omega(a^{-1/4})+M\sqrt{nN(N+1)/2}\,a^{-1/4}.
\]
Indeed, we use the continuity of $\psi$ on the set where
$\dist(\overline\xi/\sqrt a,E)<a^{-1/4}$.
On the complement we apply \eqref{wp:concentration}.

\begin{proof}[Proof of Proposition~\ref{wp:graph}]
Fix an integer $m\geq 1$. Let $P_t$ be the Bergman
projection on $X$ for the measure $e^{-t|x|^2}dV(x)$
and denote the corresponding inner product by $(\, ,\,)_t$.
By Kohn's weighted regularity theorem \cite{Ko73}
(see also \cite{Be81b} and
\cite[Theorem~5.1, p.~127]{St10}), we can choose
$t=t(m,X)>0$ sufficiently large so that
\[
\|P_t f\|_{H^m(X)}
\le C_{m,t}\|f\|_{H^m(X)}.
\]
In particular, there is no loss of derivatives.
Write
$e(x)=e^{t|x|^2}$. We first claim that for some positive integer $L$,
\begin{equation}\label{wp:projected}
 \norm{P_t(e\,\mathcal T f)}_{H^m(X)}
 \le C\norm f_{C^L(\overline Y)},\qquad f\in C^\infty(\overline Y).
\end{equation}

In fact, take $L\ge\max\{m/b,mA\}$. Then \eqref{wp:distance} gives
$d_Y(y)^L\le C d_X(x)^m$ for corresponding points. In the unweighted
inner product with a square integrable holomorphic function on $Y$,
we can replace $f$ by a function $f_L$ with
$|f_L|\le C d_Y^L\norm f_{C^L}$. To see this, take a smooth $(1,0)$
vector field $Z$ in a boundary collar with $Zd_Y=1$, and a smooth
cutoff $\chi$ supported in the collar and equal to one near
$\partial Y$. Starting with $f$, at the $j$th step subtract from
the current function, written as $d_Y^jh$ near the boundary,
\[
 \frac{1}{j+1}\operatorname{div}\big(\chi d_Y^{j+1}hZ\big),
 \qquad 0\le j<L .
\]
Near the boundary the difference is
$-d_Y^{j+1}\operatorname{div}(hZ)/(j+1)$. The divergence pairs to
zero since $Z$ annihilates the conjugate of the holomorphic test
function. For a test function in $L^2$, one first cuts off at depth
$\epsilon$. The resulting error is bounded by a constant times its
$L^1$ norm on $\{d_Y<2\epsilon\}$ and tends to zero. Repeating this
procedure $L$ times gives the desired $f_L$.

For $u\in L^2(X)\cap\mathcal O(X)$, $\mathcal T^*u$ is holomorphic. Hence
by \eqref{wp:operators} and the distance estimate,
\[
 \begin{split}
 |(\mathcal T f,u)_0|&=|(f_L,\mathcal T^*u)_0|\\
 &\le C\norm f_{C^L}\norm{d_Y^L\mathcal T^*u}_2
 \le C'\norm f_{C^L}\norm{d_X^m u}_2 .
 \end{split}
\]
Denote by $\norm v_*$ the norm of the functional on $H^m(X)$ given
by pairing with $v$ in $(\ ,\ )_t$. We have
$\norm{d_X^m u}_2\le C\norm u_*$ for the above $u$. Indeed, let
$\rho$ be smooth and positive in $X$ and equal to $d_X$ near the
boundary. By the Cauchy estimates on balls of radius $d_X(x)/4$,
followed by integration in $x$ and interchanging the integrals, one has
\[
 \norm{d_X^{m+j}\nabla^j u}_2\le C_j\norm{d_X^m u}_2 .
\]
Thus $\norm{\rho^{2m}u}_{H^m}\le C\norm{d_X^m u}_2$. Taking
$\rho^{2m}u$ as a test function gives the asserted inequality.
Since $P_t$ is self-adjoint in the weighted inner product and bounded
on $H^m(X)$, $\norm{P_tv}_*\le C\norm v_*$. It follows that
\[
 |(P_t(e\,\mathcal T f),v)_t|=|(\mathcal T f,P_tv)_0|
 \le C\norm f_{C^L}\norm v_*,\qquad v\in L^2(X).
\]
This proves \eqref{wp:projected} by duality. Here the image of $L^2(X)$
is dense in the dual of $H^m(X)$, since $H^m(X)$ is reflexive and
the annihilator of this image is zero.

Notice that \eqref{wp:projected} gives an estimate for the projection
of $e\,\mathcal T f$. One cannot simply invert the operator
$A_tg=P_t(eg)$ on the holomorphic subspace in this estimate.
Indeed, $(A_tg,g)_t=\norm g_2^2$ gives the bounded inverse in $L^2$.
On the other hand, if $P_0$ denotes the unweighted Bergman projection,
then $A_tP_0f=P_t(ef)$ by testing against holomorphic functions.
An $H^m$ estimate for $A_t^{-1}$ would thus give the corresponding
estimate for $P_0$.

We now apply \eqref{wp:projected} simultaneously to all monomials.
Write
\[
 g_a=\mathcal T v_a,\qquad U_a=P_t(e g_a),
\]
where $\mathcal T$ acts in $y$ and $P_t$ in $x$. Thus, in the case of
$\mathcal T_-$, for a regular value $x$ one has
\[
 g_a(x)(\xi)=\sum_{i=1}^q J_{G_i}(x)
           \exp\big(\sqrt a\,G_i(x)\cdot\xi\big).
\]
In either case $g_a$ is a holomorphic $\mathcal H$-valued function in
$L^2(X;\mathcal H)$, and $U_a\in H^m(X;\mathcal H)$ for each fixed $a$.
Indeed,
\[
 v_a(y)(\xi)=\sum_{\alpha\in\mathbb N_0^n}
 \frac{a^{|\alpha|/2}y^\alpha}{\sqrt{\alpha!}}\,
 \frac{\xi^\alpha}{\sqrt{\alpha!}} .
\]
The normalized monomials in $\xi$ are orthonormal in $\mathcal H$, and
the sum of the squares of the $C^L(\overline Y)$ norms of their
coefficients is bounded, for $R>1+\sup_Y|y|$, by
\[
 C_L\sum_{k=0}^\infty (1+k)^{2L}\frac{(naR^2)^k}{k!}<\infty .
\]
Consequently the assertions follow by applying the $L^2$ bound and
\eqref{wp:projected} to the coefficients. The bounds for $P_t$ on
$L^2$ and $H^m$ hold also for $\mathcal H$-valued functions by expanding
in an orthonormal basis of $\mathcal H$.

Choose $p_\nu,\phi_\nu$ as in \eqref{wp:approx}. Let $M_\nu$ be
multiplication on $\mathcal H$ by $\phi_\nu(\overline\xi/\sqrt a)$, and set
\[
 R_a(x)=I-e(x)\sum_{\nu=1}^l\overline{p_\nu(x)}M_\nu .
\]
For a holomorphic polynomial $p$ one has
$P_t(\overline p h)=P_t(\overline p P_t h)$, as is seen by taking the inner
product with a holomorphic function. Since $M_\nu$ commutes with
$P_t$ and $P_tg_a=g_a$, we obtain
\begin{equation}\label{wp:identity}
 g_a=P_t(R_a g_a)+\sum_{\nu=1}^l
               P_t\big(\overline{p_\nu}M_\nu U_a\big).
\end{equation}
The last sum belongs to $H^m(X;\mathcal H)$. Notice that the functions
$\phi_\nu$ occur only in the auxiliary variable. In particular, the
multiplications $M_\nu$ need not preserve holomorphicity in $\xi$.
This is why we have taken $\mathcal H$ to be the full Gaussian $L^2$ space.

We claim that for any nonnegative integer $m$, there exists
$a_m\ge1$ such that
\begin{equation}\label{wp:claim}
 g_a\in H^m(X;\mathcal H)\quad\hbox{for all }a\ge a_m .
\end{equation}
For $m=0$ we have already proved this with $a_0=1$. Suppose that
\eqref{wp:claim} holds for $m-1$ and let $a\ge a_{m-1}$. We would like
to estimate the derivatives of order $m$ in \eqref{wp:identity}. As
these derivatives are not yet known to be in $L^2$, we proceed as
follows.

For $0<r<1$ and $h\in L^2(X;\mathcal H)$, write
\[
 K_r(h)=\inf_{h=h_0+h_1}
 \left(\norm{h_0}_2+r^m\norm{h_1}_{H^m}\right).
\]
By our choice of $t$, $K_r(P_th)\le C_tK_r(h)$. Also, if
$K_r(h)\le Cr^m$ for all sufficiently small $r$, then $h\in H^m$.
Indeed, in this case we can choose a sequence of decompositions
with $h_0\to0$ in $L^2$ and $h_1$ uniformly bounded in $H^m$.
The assertion follows by weak compactness.

Take a finite smooth partition of unity subordinate to interior
coordinate neighborhoods and boundary coordinate neighborhoods
in which $X$ is represented by the upper half-space in $\R^{2n}$.
Write $h_\nu$ for the corresponding pieces in these coordinates,
extended by zero across the artificial edges of the charts. Let
$T_u h(x)=h(x+u)$ and $\Delta_u=T_u-I$. Put
\[
 \omega_r(h)=\sum_\nu\ \sup_{u_1,\ldots,u_m\in[0,mr]^{2n}}
       \norm{\Delta_{u_1}\cdots\Delta_{u_m}h_\nu}_2 .
\]
Here we take the $L^2$ norm over the whole space or the upper
half-space, as the case may be. Notice that the translations are
all taken in directions which carry the upper half-space into itself.
For $h\in H^{m-1}(X;\mathcal H)$ and $r$ sufficiently small, we have
\begin{equation}\label{wp:differences}
 \begin{split}
 \omega_r(h)&\le C_1 K_r(h),\\
 K_r(h)&\le C_2\big(\omega_r(h)+r^m\norm h_{H^{m-1}}\big),
 \end{split}
\end{equation}
where $C_1$ and $C_2$ depend only on $m$ and the coordinate
neighborhoods with their cutoffs.

To see the first inequality, decompose $h=h_0+h_1$. We use the
boundedness of translations on $L^2$ for $h_0$ and integrate the
directional derivatives of order $m$ for $h_1$. For the second
inequality, let $e_j$ be the $j$th coordinate vector in $\R^{2n}$
and write
\[
 Q_j=\frac1r\int_0^r T_{u e_j}\,du,\qquad
 Q=\prod_{j=1}^{2n}Q_j,\qquad S=I-(I-Q^m)^m .
\]
Then $(I-S)h_\nu$ is, up to sign, an average of $m$-fold differences
of $h_\nu$ occurring in the definition of $\omega_r$. On the other
hand, $S$ is a linear combination of the operators $Q^{mi}$ with
$1\le i\le m$. For $|\alpha|=m$ we have, in the sense of distributions,
\[
 \partial^\alpha Q^{mi}h_\nu
    =r^{-m}\prod_{j=1}^{2n}
        \big(Q_j^{mi-\alpha_j}\Delta_{re_j}^{\alpha_j}\big)h_\nu .
\]
Thus all the derivatives of order $m$ of $S h_\nu$ have $L^2$
norm bounded by $Cr^{-m}\omega_r(h)$, while those of lower order
are bounded in $L^2$ by $C\norm h_{H^{m-1}}$. Multiplying $S h_\nu$
by a fixed smooth cutoff equal to one in a neighborhood of the
support of $h_\nu$ in the chart, pulling back to $X$ and summing
over $\nu$, we obtain $h_1$. Taking $h_0=h-h_1$ proves the second
inequality of \eqref{wp:differences}.

We apply \eqref{wp:differences} to \eqref{wp:identity}. Since $R_a$ is
smooth in $x$ in the operator norm, $R_ag_a\in H^{m-1}$ by the
induction hypothesis. We thus have
\begin{equation}\label{wp:absorb}
 K_r(g_a)\le C_t C_2\,\omega_r(R_ag_a)+C_{a,\eta} r^m .
\end{equation}
The constant $C_{a,\eta}$ here and in what follows may depend on the
polynomials and functions chosen in \eqref{wp:approx}.

In a fixed coordinate neighborhood write $g$ for the corresponding
piece of $g_a$. We use the same notation $R_a$ for its expression
in the local coordinates multiplied by a cutoff equal to one on a
fixed neighborhood of the support of $g$. For $J=\{1,\ldots,m\}$
and $I\subset J$, let $\Delta_I=\prod_{i\in I}\Delta_{u_i}$ and
$u_I=\sum_{i\in I}u_i$, with $\Delta_\varnothing$ the identity.
We have
\[
 \Delta_J(R_ag)=R_a\Delta_Jg+
  \sum_{\varnothing\ne I\subseteq J}
      (\Delta_I R_a)T_{u_I}\Delta_{J\setminus I}g .
\]
For each term in the sum we have an $L^2$ bound
$C_{a,\eta}r^{|I|}r^{m-|I|}$, since $m-|I|\le m-1$.

We now estimate the first term. Fix the increments $u_1,\ldots,u_m$.
At almost every point, $\Delta_Jg$ is a linear combination of at
most $2^m q$ functions of the form $v_a(y)$. In fact there are at
most $2^m$ vertices in the difference and each vertex contributes
at most $q$ points. In the case of $\mathcal T_-$ we omit the finitely
many translates of the set of critical values in local coordinates.
These sets have measure zero. The supremum over the increments will
be taken only after taking the $L^2$ norm.

Let $x$ be the point in $X$ corresponding to the initial vertex.
If $\Delta_Jg$ is nonzero, our cutoff on $R_a$ equals one there
for all small $r$. For each $y$ occurring in the above linear
combination, there is a pair $(x',y)\in\Gamma$ with
$|x-x'|\le C_m r$. Write
\[
 \psi_x(y)=1-e(x)\sum_{\nu=1}^l\overline{p_\nu(x)}\phi_\nu(y).
\]
It follows from \eqref{wp:approx} that at each such $y$,
\[
 |\psi_x(y)|\le \norm e_\infty\eta+C_\eta r .
\]
For a fixed choice in \eqref{wp:approx}, the functions $\psi_x$ have
a common bound and a common modulus of continuity in $y$. As $R_a(x)$
is multiplication by $\psi_x(\overline\xi/\sqrt a)$, we may now apply
\eqref{wp:multiplier} with $N=2^mq$. Integrating in $x$ in the local
coordinates and summing over the charts, we get
\[
 \begin{split}
 \omega_r(R_ag_a)
 &\le\big(\norm e_\infty\eta+C_\eta r+
           \varepsilon_{a,\eta}\big)\omega_r(g_a)+C_{a,\eta}r^m,
 \end{split}
\]
where $\varepsilon_{a,\eta}\to0$ as $a\to\infty$. In particular
the possible cancellation among the branches near a critical value
causes no difficulty in this estimate.

Set $C_*=C_t C_2 C_1$. We first choose $\eta>0$ so small that
$C_*\norm e_\infty\eta\le1/6$, and fix the approximation in
\eqref{wp:approx}. Next choose $a_m\ge a_{m-1}$ so large that
$C_*\varepsilon_{a,\eta}\le1/6$ for $a\ge a_m$. Finally choose
$r>0$ so small that $C_*C_\eta r\le1/6$. By \eqref{wp:differences}
and \eqref{wp:absorb} we obtain
\[
 K_r(g_a)\le\tfrac12 K_r(g_a)+C'_{a,\eta}r^m .
\]
Since $K_r(g_a)$ is finite for every $r>0$, we have
$K_r(g_a)\le2C'_{a,\eta}r^m$ for all small $r$. This proves
\eqref{wp:claim} by induction.

Taking the coefficient of the normalized monomial corresponding to
$\alpha$, we obtain
\[
 \left(g_a(x),\frac{\xi^\alpha}{\sqrt{\alpha!}}\right)_{\mathcal H}
   =\frac{a^{|\alpha|/2}}{\sqrt{\alpha!}}\mathcal T(y^\alpha)(x).
\]
For each $m$ we
can take any one $a\ge a_m$. Hence $\mathcal T(y^\alpha)\in H^m(X)$ for
every $m$, and Proposition~\ref{wp:graph} follows from the Sobolev
embedding theorem.
\end{proof}

To recover the components of $F$ from the functions
$J_F(P\circ F)$, we need the following local version
of the division theorem of Bell and Catlin \cite{BC82}
and Diederich and Forn\ae ss \cite[Theorem~3]{DF82}.
We shall also apply it to certain symmetric functions
of the inverse images. For completeness, we give a
short proof by polynomial interpolation.

\begin{lemma}\label{wp:division}
Let $X$ be a smoothly bounded domain in $\C^n$, $p\in\partial X$
and $H,f\in\mathcal O(X)$. Suppose that $Hf^j$ is smooth up to the
boundary near $p$ for each integer $j\ge0$. If $H$ does not vanish
to infinite order at $p$, then $f$ is smooth up to the boundary near $p$.
\end{lemma}

\begin{proof}
Write $[u^k]$ for the coefficient of $u^k$ in the Taylor expansion
at the origin. Since $H$ is holomorphic in $X$ and smooth up to
$\partial X$ near $p$, its jet at $p$ contains only holomorphic
derivatives. Thus for some integer $k\ge0$, a bounded open ball
$B$ of directions in $\C^n$ and a neighborhood $U$ of $p$, we have
\begin{equation}\label{wp:jet}
 \big|[u^k]H(x+uv)\big|\ge c>0,\qquad x\in U\cap X,\quad v\in B .
\end{equation}
Shrinking $U$ once, we may assume that all derivatives of
$Hf^j$, $0\le j\le k+1$, are bounded in $U\cap X$.

We prove by induction on $\ell$ that the derivatives of $f$ of
order $\ell$ are bounded in $U\cap X$. Subtract from $f(x+uv)$
its Taylor polynomial in $u$ of degree $\ell-1$, taken to be zero
if $\ell=0$. Denote the difference by
$h(u)=b u^\ell+O(u^{\ell+1})$. By the induction hypothesis the
coefficients of the polynomial subtracted are uniformly bounded.
Expanding the powers of $h$, we see that
\[
 D_j=[u^{\ell j+k}]\big(H(x+uv)h(u)^j\big),\qquad 1\le j\le k+1,
\]
are bounded independently of $x$ and $v$. Suppose $|b|\ge1$. Consider
the polynomial in $T$ given by
\[
 R(T)=[u^k]\left\{H(x+uv)\sum_{a=0}^k
       \binom{T}{a}\left(\frac{h(u)}{b u^\ell}-1\right)^a\right\}.
\]
It has degree at most $k$ and $R(j)=D_j/b^j$ for $1\le j\le k+1$,
since $h(u)/(b u^\ell)-1$ vanishes at $0$. By interpolation at
$1,\ldots,k+1$ and \eqref{wp:jet},
\[
 c\le |R(0)|\le C\max_{1\le j\le k+1}|R(j)|\le C'/|b| .
\]
This bounds $b$ uniformly. Since $b$ is a homogeneous polynomial
of degree $\ell$ in $v$, equivalence of norms on this finite
dimensional space gives the desired bounds for all derivatives
of order $\ell$. The neighborhood $U$ is independent of $\ell$.
Integrating the derivatives of the next order along short paths
in a boundary coordinate neighborhood proves the continuity up to
the boundary of each derivative of $f$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{wp:main}]
By the observation following Proposition~\ref{wp:graph}, for any
holomorphic polynomial $P$ the function
\[
 T_P(w)=\sum_{i=1}^q J_{G_i}(w)P(G_i(w))
\]
is smooth on $\overline D$. We claim that the same is true for
the symmetric product $S_P(w)=\prod_{i=1}^q P(G_i(w))$. This
product is bounded and holomorphic away from the critical values,
and hence extends holomorphically to $D$. At a critical value the
product is taken with multiplicities.

Let $w$ be a regular value. Write $z_i=G_i(w)$ and $a_i=J_{G_i}(w)$.
For a complex linear function $\lambda$ on $\C^n$ set
\[
 H_\lambda(w)=\prod_{i=1}^q a_i
      \prod_{1\le i<j\le q}\big(\lambda(z_i)-\lambda(z_j)\big)^2 .
\]
For any nonnegative integer $k$, we have
\begin{equation}\label{wp:vandermonde}
 H_\lambda S_P^k
    =\det\big[T_{\lambda^{i+j}P^k}\big]_{0\le i,j<q}.
\end{equation}
Indeed, write $V=(\lambda(z_j)^i)_{0\le i<q,\,1\le j\le q}$.
The matrix on the right is then
\[
 V\operatorname{diag}\big(a_1P(z_1)^k,\ldots,a_qP(z_q)^k\big)V^{\mathsf t},
\]
and $\det V$ is the Vandermonde determinant. Taking $k=0$ in \eqref{wp:vandermonde}, we see that $H_\lambda$
extends holomorphically to $D$ and smoothly to $\overline D$.
Thus \eqref{wp:vandermonde} holds throughout $D$.

We next show that for each $p\in\partial D$ we can choose $\lambda$
so that $H_\lambda$ does not vanish to infinite order at $p$.
We use the following elementary fact. For each positive integer $N$
one can choose finitely many complex linear forms of norm one
and a constant $c_N>0$ such that, given any $N$ vectors $v_1,\ldots,v_N$,
one of these forms satisfies $|\lambda(v_j)|\ge c_N|v_j|$ for all $j$.
Indeed, after discarding zero vectors and normalizing the others, we
can choose a form which does not vanish on any of them. The assertion
follows by compactness of the product of unit spheres.

Let $\nu$ be the outward unit normal at $p$ and fix $M>n$. The
volume of the image under $F$ of the set $\{|J_F|\le r^M\}$ is
at most $r^{2M}\vol(\Omega)$ by the change of variables formula.
For all sufficiently small $r>0$ we can therefore choose
$w_r\in B(p-r\nu,r/4)$ outside this image. In particular $w_r$ is a
regular value. For every $z_i$ over $w_r$ we have
$|J_F(z_i)|>r^M$ and $d_\Omega(z_i)\ge c r^{1/b}$ by
\eqref{wp:distance}. The Cauchy estimates on balls of radius
$c' r^{1/b}$ about the $z_i$ give $|F'|\le Cr^{-1/b}$ and
$|F''|\le Cr^{-2/b}$ on smaller concentric balls. It follows that
\[
 |a_i|\ge c r^{n/b},\qquad
 |F'(z_i)v|\ge c r^{M+(n-1)/b}|v|,\quad v\in\C^n .
\]
For the second inequality we used the fact that the product of the
singular values of $F'(z_i)$ is $|J_F(z_i)|$. Taylor expansion of
$F(z_j)-F(z_i)=0$ now gives
\[
 |z_i-z_j|\ge c r^{M+(n+1)/b},\qquad i\ne j,
\]
when $z_j$ lies in the smaller ball about $z_i$. Otherwise the
inequality follows from the radius of the ball.

Choosing a form as above for all the differences $z_i-z_j$ and
passing to a sequence $r\to0$, we obtain one fixed $\lambda$ with
\[
 |H_\lambda(w_r)|
 \ge c r^{qn/b+q(q-1)(M+(n+1)/b)} .
\]
For $q=1$ the product over the pairs is empty and no choice of
direction is needed. Since $|w_r-p|\approx r$, Taylor's formula
along the segments from $p$ to $w_r$ in an interior tangent ball
rules out infinite order vanishing. Applying Lemma~\ref{wp:division}
to \eqref{wp:vandermonde} proves that $S_P\in C^\infty(\overline D)$.

For any linear form $\lambda$, let
\[
 \chi_\lambda(w,T)=\prod_{i=1}^q (T-\lambda(z_i)).
\]
Evaluating $S_{T-\lambda}$ at $q+1$ distinct constants $T$ shows
that the coefficients of this monic polynomial are smooth on
$\overline D$. Let $\Gamma_F$ denote the closure of the graph of
$F$ in $\overline\Omega\times\overline D$. For any $(z,w)\in\Gamma_F$,
we have $\chi_\lambda(w,\lambda(z))=0$ by continuity. If for some
$w$ there were $q+1$ distinct points $z$ in this fiber, a linear
form separating them would give $q+1$ distinct roots of a monic
polynomial of degree $q$. Thus every fiber over $\overline D$
contains at most $q$ points.

We can now apply Proposition~\ref{wp:graph} to $\mathcal T_+$. Indeed, fix
$w_0\in\overline D$. By choosing a linear form separating the
points of the fiber over $w_0$ and interpolating in one variable,
we obtain a polynomial $p$ with $\overline{p(z)}=e^{-t|z|^2}$
on this fiber. By compactness of $\Gamma_F$, the inequality
$|\overline{p(z)}-e^{-t|z|^2}|<\eta$ holds on all fibers over
a neighborhood of $w_0$. A finite covering of $\overline D$ and
a partition of unity subordinate to it give \eqref{wp:approx}, upon
extending the partition functions continuously with compact support
to $\C^n$. Consequently
\begin{equation}\label{wp:forward}
              J_F(P\circ F)\in C^\infty(\overline\Omega)
\end{equation}
for every holomorphic polynomial $P$.

It remains to show that $J_F$ does not vanish to infinite order at
any point of $\partial\Omega$. Let $r=d_\Omega(z)$ and $w=F(z)$.
We claim that for some $\delta>0$ independent of $z$ and for all
sufficiently small $r$,
\begin{equation}\label{wp:ball}
 B(w,\delta r^{A+q})\subset F(B(z,r/8)).
\end{equation}
By \eqref{wp:distance} the ball on the left is contained in $D$.
Take $w'$ in this ball and let $z'_1,\ldots,z'_q$ be its inverse
images counted with multiplicities. Choose a unit linear form
$\lambda$ as above for the vectors $z-z'_i$. For
$P(\zeta)=\lambda(z)-\lambda(\zeta)$, the function $S_P$ vanishes
at $w$ and is bounded on $D$ independently of $z$ and $\lambda$.
By the Cauchy estimate on a ball of radius $c r^A$ about $w$,
\[
 c_q^q\prod_{i=1}^q|z-z'_i|\le |S_P(w')|\le C\delta r^q .
\]
Choosing $\delta$ sufficiently small, we see that at least one
$z'_i$ belongs to $B(z,r/8)$. This proves \eqref{wp:ball}. Hence
\[
 c r^{2n(A+q)}
 \le \int_{B(z,r/8)}|J_F|^2\,dV
 \le C r^{2n}\sup_{B(z,r/8)}|J_F|^2 .
\]
Taking $z$ on the inward normal at any given boundary point, we
conclude that $J_F$ cannot vanish to infinite order there. Finally,
taking $P(w)=w_j^k$ in \eqref{wp:forward} for $k=0,1,\ldots$, and
applying Lemma~\ref{wp:division} to $J_F$ and $F_j$, we obtain
$F_j\in C^\infty(\overline\Omega)$ for each $j$. This completes the
proof of Theorem~\ref{wp:main}.
\end{proof}

\begin{remark}
When $F$ is biholomorphic, $q=1$ and $S_P=P\circ F^{-1}$. Thus the
proof also gives the smooth extension of $F^{-1}$ to $\overline D$,
without any initial boundary assumption on $F^{-1}$. The two
extensions are inverse to each other by continuity.
\end{remark}

  \section{\bf Boundary continuity of biholomorphic mappings}


We now show that the cluster set of a biholomorphic mapping at
each boundary point consists of a single point. More precisely,
we have the following

\begin{theorem}\label{bc:main2}
Let $\Omega$ and $D$ be bounded pseudoconvex domains in $\mathbb C^n$
with $C^\infty$ boundaries. Then any biholomorphic mapping
$F\colon\Omega\to D$ extends to a homeomorphism of $\overline\Omega$
onto $\overline D$. Moreover, the extensions of $F$ and $G=F^{-1}$
are H\"older continuous of some order $\gamma>0$.
\end{theorem}

We first compare the complex conormals by modifying the boundary
distance on $D$ by a factor depending on $F$. A reflection argument
on transverse complex lines then gives a continuous nonnegative
function on $\partial\Omega$. We shall see in Sect.~\ref{bc:sec:sets}
that its vanishing at a point precludes even the existence of a
limit of $F$ along the normal at that point. To exclude such zeros
we compare the images of two points on the same normal by means of
a holomorphic mapping of a strip.

Pseudoconvexity enters through the plurisubharmonic exhaustions,
the Levi form estimate \eqref{bc:eq:gcurv} and
Lemma~\ref{bc:lem:discV}. It also enters \eqref{bc:tr:in2}
through the disc estimate \eqref{bc:eq:gnorm} for $G$, and
\eqref{bc:tr:in4} through the nonnegativity of the tangential
Levi form on $\partial D$.
Biholomorphy gives a single global inverse and allows us to interchange
the two mappings. We use smoothness for the interpolation estimates
and the Taylor extension below. We do not assert a finite-smoothness
version here.

\subsection{A modification of the boundary distance}\label{bc:sec:normalpot}

Let $\Omega,D,F,G$ be as in Theorem~\ref{bc:main2}.
Write $d$ and $s$ for the boundary distances on $\Omega$ and $D$,
made smooth and positive in the interiors. Set $v=s\circ F$ and
$Y=G'\circ F$. We recall from \cite[Lemma~3.1]{Ra78} that for
some $A\ge1$ and $0<b\le1$,
\begin{equation}\label{bc:eq:gpower}
 c d^A\le v\le C d^b.
\end{equation}
Indeed, each domain admits a negative plurisubharmonic exhaustion
equal near the boundary to $-(-\rho)^\eta$ for a smooth defining
function $\rho$ and $0<\eta<1$ \cite{DF77}. Apply the Hopf lemma to
the pullbacks by $F$ and $G$, using interior tangent balls of fixed
radius. All  estimates apply equally to $G$.
We fix $A,b$ so that \eqref{bc:eq:gpower} holds in both directions,
increasing $A$ at this stage so that $1/A\le b$. Fix
$\kappa=b/8$ and an integer $M>2A+10$ for the Taylor extension.
These choices are kept throughout the section. In
\eqref{bc:eq:gpull}, $dP$ denotes the differential of $P$, whereas
the powers of $d$ on the right refer to the boundary distance.

Near $\partial D$ put $\rho=-s$, $\nu=\nabla\rho$, $N=\partial\rho$,
$E=4N^*=2\nu$ and $L=\mathcal L_\rho$, linear in the first argument.
Thus, $NE=1$ and $d\rho(X)=2\Re(NX)$ under the usual identification
of complex vectors with real vectors. We use $\partial_\xi$
for the $(1,0)$ directional derivative in the direction $\xi$.
Write
\[
 \begin{gathered}
 T_X=X-E NX,\quad a(X)=L(X,E),\quad \alpha=a+\overline a,\\
 \sigma(X)=|NX|+\big(L(T_X,T_X)+C_1s|X|^2\big)^{1/2}.
 \end{gathered}
\]
As $T_X$ is complex tangent at the nearest boundary point,
pseudoconvexity allows us to take $C_1$ so that the radicand
dominates $s|X|^2$. We use subscripts to distinguish the domains.
For a holomorphic disc $h$ in the collar our convention gives
\[
 h^*\alpha=a(h')\,d\zeta+\overline{a(h')}\,d\bar\zeta .
\]

\begin{lemma}
Let $h$ map the unit disc holomorphically into $D$ and put
$u=s\circ h$. For $t=u(0)$ sufficiently small and $|\zeta|\le1/8$
we have, with $M_0$ independent of $h$,
\begin{equation}\label{bc:eq:discratio}
 C^{-1}(1+|\log t|)^{-M_0}\le u(\zeta)/t\le C(1+|\log t|)^{M_0} .
\end{equation}
At the center, for every $\epsilon>0$,
\begin{equation}\label{bc:eq:gnorm}
 |Nh'(0)|\le C_\epsilon t^{1-\epsilon},\qquad
 \sigma(h'(0))\le C_\epsilon t^{(1-\epsilon)/2}.
\end{equation}
Consequently, at $F(z)$, for $|\xi|=1$,
\begin{equation}\label{bc:eq:gder}
 |F'|\le C/d,\quad |NF'|\le C_\epsilon v^{1-\epsilon}/d,\quad
 \sigma(F'\xi)\le C d^{-1+b/4}.
\end{equation}
\end{lemma}

\begin{proof}
Estimate \eqref{bc:eq:discratio} also follows from
B{\l}ocki~\cite[Theorem~1.2]{Bl05}. Indeed, for the pluricomplex
Green function of $D$ with pole at $h(0)$ we have
$g_{D,h(0)}(h(\zeta))\le\log|\zeta|$ by the subharmonic
comparison on the disc. Thus $h(\{|\zeta|\le1/8\})$ lies in
the sublevel set $\{g_{D,h(0)}\le-1\}$, and the exhaustion
above gives the hypothesis of that theorem.

We give a direct proof. Center a disc at whichever of $0,\zeta$ gives the larger
value $m$ of $u$. On the disc of radius $cm$ we have $u\ge m/2$
by Cauchy's estimate. The negative of the exhaustion composed
with $h$ is superharmonic and comparable to $u^\eta$. Comparing
on the annulus of radii $cm,1/2$ with the harmonic function
$c'm^\eta\log(2r)/\log(2cm)$ gives
$m^\eta\le C(1+|\log m|)\min(t,u(\zeta))^\eta$. Inside the
smaller circle this follows directly from $u\ge m/2$.
As $m\ge t$ and $m$ is bounded, we obtain \eqref{bc:eq:discratio}.

On smaller discs all derivatives of $u$ are uniformly bounded.
It follows from \eqref{bc:eq:discratio} that
$|D^ju(0)|\le C_{j,\epsilon}t^{1-\epsilon}$ for every $\epsilon>0$. Indeed, a function bounded by $\lambda<1$ with
bounded derivatives of order $k>j$ has interior derivatives of
order $j$ bounded by $C\lambda^{1-j/k}$, by estimating its Taylor
polynomial on balls of radius $\lambda^{1/k}$. Here, for
$0<\epsilon<1$, take $k>2j/\epsilon$ and
$\lambda=Ct(1+|\log t|)^{M_0}$. Then
$\lambda^{1-j/k}=O(t^{1-\epsilon})$, since the remaining power
of $t$ absorbs the logarithmic factor.
Now $u_\zeta=-Nh'$ and $u_{\zeta\bar\zeta}=-L(h',h')$.
Replacing $h'$ by $T_{h'}$ in this Levi form changes it by
$O_\epsilon(t^{1-\epsilon})$ by the first derivative estimate and
boundedness of $h'(0)$. This proves \eqref{bc:eq:gnorm}.
Taking $h(\zeta)=F(z+cd(z)\zeta\xi)$, $|\xi|=1$, gives
\eqref{bc:eq:gder} by \eqref{bc:eq:gpower}, with $\epsilon=1/2$
in the estimate for $\sigma$.
\end{proof}

The following estimate is a quantitative version of
the fundamental observation of Boas and Straube
\cite{BS93} that the differential of the D'Angelo
form vanishes on pairs of Levi-null vectors.

\begin{lemma}
For all real vectors $X,Y$ at points of the inner collar of $\partial D$,
\begin{equation}\label{bc:eq:gcurv}
 |d\alpha(X,Y)|\le C\big(\sigma(X)|Y|+|X|\sigma(Y)\big).
\end{equation}
\end{lemma}

\begin{proof}
It suffices to consider complex tangential unit vectors $x,y$
on $\partial D$. Indeed, $|X-T_X|=2|NX|$, and passing to the
nearest boundary point changes the coefficients of $d\alpha$ and
$L$ by $O(s)$. Write $I$ for the
complex structure, $B=D^2\rho$, $T=I\nu$ and
$\theta=\langle T,\cdot\rangle$ on $\partial D$. Since $B\nu=0$,
\[
 \begin{aligned}
 d\theta(T,x)&=-B(Ix,T)=-\alpha(x),\\
 g(x,y):=d\theta(x,Iy)&=B(x,y)+B(Ix,Iy).
 \end{aligned}
\]
Thus $g(x,x)=4L(x,x)\ge0$. Extend $x,y$ by orthogonally projecting
constant fields onto $\ker\theta$. As $\alpha(T)=0$, Cartan's
formula gives
\[
 d\alpha(x,y)=-T[d\theta(x,y)]
             +d\theta([T,x],y)+d\theta(x,[T,y]).
\]
The $T$ components $\alpha(x)T,\alpha(y)T$ of the brackets cancel
in this sum. The remaining bracket terms are bounded by
$C(\sqrt{g(x,x)}+\sqrt{g(y,y)})$ by Cauchy--Schwarz. The same
holds for the first term by polarizing $g(x,-Iy)$. Indeed, along
the flow of $T$ the functions $g(x\pm Iy,x\pm Iy)$ are nonnegative
with uniformly bounded second derivatives, so their derivatives
are bounded by a constant times their square roots by Taylor's
formula. This proves \eqref{bc:eq:gcurv}.
\end{proof}

Put $\mathbf n=\nabla d$ and $H(z,r)=F(z+r\mathbf n(z))$. Choose
$d_1,r_0>0$ so small that, for $d(z)<2d_1$ and $0\le r\le r_0$,
$d(z+r\mathbf n(z))=d(z)+r$ and $C(2d_1+r_0)^b$ is less than
the width of the collar where $\alpha_D$ is defined. Thus, by
\eqref{bc:eq:gpower}, $H(z,r)$ stays in that collar. Set
\[
 P=P_F=-\int_0^{r_0}\alpha_H(H_r)\,dr,\qquad V_F=v e^{-P}.
\]
Multiply the defining integral for $P$ by a smooth cutoff in $d$
equal to one for $d\le d_1$ and zero for $d\ge3d_1/2$, and set $P=0$
farther inside. We use $V_F=v e^{-P}$ with this extension.

\begin{lemma}
For $0<d<d_1$ and $\kappa=b/8$ as fixed above,
\begin{equation}\label{bc:eq:gpull}
 \begin{gathered}
 |P|\le C(1+|\log d|),\quad |D^jP|\le C_jd^{-j}\quad(j\ge1),\\
 |D^j(dP-F^*\alpha)|\le C_jd^{-1-j+\kappa}\quad(j\ge0).
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Indeed, integrate the Cauchy estimates at distance $d+r$ for
the first line. Differentiating, we have
\[
 (dP-F^*\alpha)(X)=-\alpha_{H(z,r_0)}(H_X(z,r_0))
                 -\int_0^{r_0}d\alpha(H_X,H_r)\,dr .
\]
For $|X|=1$ the integrand is $O((d+r)^{-2+b/4})$ by
\eqref{bc:eq:gder} and \eqref{bc:eq:gcurv}. On rescaling the ball of
radius $d(z)/4$ to unit size the pulled back difference is thus
$O(d(z)^{b/4})$ with bounded derivatives of every order.
For $j\ge1$ interpolation with $k>2j$ gives the exponent
$(b/4)(1-j/k)\ge b/8=\kappa$. Scaling back costs $d(z)^{-j}$
for the derivatives and $d(z)^{-1}$ for the one-form itself.
This proves \eqref{bc:eq:gpull}.
\end{proof}

We give the calculation for the modified distance on a disc,
as we shall need it again for mappings of a strip.

\begin{lemma}\label{bc:lem:discV}
Let $h$ map the unit disc holomorphically into $D$, with $h(0)$
in the collar where $s$ is the boundary distance, and put $u=s\circ h$.
Let $t>0$ be a small parameter such that
$c t^{A_1}\le u(0)\le C t^{b_1}$ for fixed $A_1,b_1>0$.
For $\phi$ real and smooth put $B=\phi_\zeta-a(h')$.
If $|B|+|B_{\bar\zeta}|\le C t^{\kappa_1}$ at zero for some
$\kappa_1>0$, then there, for some $\lambda>0$,
\begin{equation}\label{bc:eq:discV}
 \Delta(u e^{-\phi})\le C t^\lambda u e^{-\phi}.
\end{equation}
\end{lemma}

\begin{proof}
Write $X=h'$, $T=X+u_\zeta E$. As
$a(X)=4\sum_{j,l}\rho_{j\bar l}X_j\rho_l$, differentiation gives
\[
 \begin{aligned}
 u_{\zeta\bar\zeta}
 &=-L(T,T)+2\Re(a(X)\overline{u_\zeta})+L(E,E)|u_\zeta|^2,\\
 \Re\partial_{\bar\zeta}a(X)
 &=D_\nu L(X,X)+4\sum_l|L(X,e_l)|^2\\
 &\ge D_\nu L(X,X)+|a(X)|^2 .
 \end{aligned}
\]
Here $(e_l)$ is the standard basis, $X$ is fixed in $D_\nu$ and
$|E|=2$. In differentiating $ue^{-\phi}$, the terms involving
$\Re(a(X)\overline{u_\zeta})$ cancel. Also
$|\phi_\zeta|^2-\phi_{\zeta\bar\zeta}\le-D_\nu L(X,X)+O(t^{\kappa_1})$.
Replacing $X$ by $T$ in this last derivative costs
$O(|u_\zeta|)=O(u^{1-\epsilon})$ by \eqref{bc:eq:gnorm}. Thus
\[
 \frac{(u e^{-\phi})_{\zeta\bar\zeta}}{u e^{-\phi}}
 \le -\frac{L(T,T)}u-D_\nu L(T,T)
       +C_\epsilon(u^{1-2\epsilon}+t^{\kappa_1} u^{-\epsilon}).
\]
The first two terms sum to $-L(h+u\nu;T,T)/u+O(u)$.
By pseudoconvexity we are done on taking
$0<\epsilon<\min(1/2,\kappa_1/A_1)$.
In particular, one may take
$\lambda=\min\{b_1(1-2\epsilon),\kappa_1-A_1\epsilon\}>0$.
\end{proof}

Apply Lemma~\ref{bc:lem:discV} to $F$ and $P$ on coordinate discs
of radius $cd$ with $t=d(z)$. The hypotheses follow from
\eqref{bc:eq:gpower} and \eqref{bc:eq:gpull} upon rescaling. We obtain
\begin{equation}\label{bc:eq:gV}
 \Delta V_F\le C d^{-2+\lambda}V_F,\qquad
 V_F\ge c d,\qquad U_F:=d/V_F\le C.
\end{equation}
Indeed, $d+d^{1+\gamma}$ is a subsolution for
$\Delta-Cd^{-2+\lambda}$ near the boundary if
$0<\gamma<\min(1,\lambda)$. On the inner boundary of a small collar,
$V_F$ dominates a small positive multiple of this function. Since
the lower limit of the difference on $\partial\Omega$ is nonnegative,
the assertion follows by the minimum principle.

On parallel complex lines uniformly transverse to $\partial\Omega$
write $\nabla_0,\Delta_0$ for the gradient and Laplacian. Then
\begin{equation}\label{bc:eq:penergy}
 |\nabla_0P|^2+|\Delta_0P|\le C|\nabla_0F|^2+C d^{-2+\kappa}
 \le\Delta_0\Psi ,
\end{equation}
where $\Psi=C'(|F|^2-d^\beta)$, $0<\beta<\kappa$ and $C'$ is
large. Indeed, take the divergence in \eqref{bc:eq:gpull} along the
lines and use $\Delta_0F=0$, $|\nabla_0d|\ge c$.

\subsection{Comparison of the complex conormals}\label{bc:sec:logtrace}

For $L>1$ and fixed small $d_0>0$ put
\[
 \mathcal A_{\Omega,L}(h)=\frac1L
 \int_{\{e^{-L}<d<d_0\}} h\,\frac{dV}d
\]
and similarly on $D$. These measures have uniformly bounded mass.
Fix on the coordinate patch a family of parallel complex lines
uniformly transverse to $\partial\Omega$. On each line parametrize
the boundary arc by $c(x)$ with $ic'(x)$ pointing inward. Let $c$
depend smoothly on the line parameters. For $\zeta=x+iy$ put
\[
 (Z,\widehat N)(\zeta)=
 \sum_{j=0}^M\frac{(iy)^j}{j!}
 \frac{d^j}{dx^j}(c,N_\Omega\circ c)(x),\qquad
 \widetilde N_\Omega\circ Z=\widehat N.
\]
Then $Z$ gives local coordinates on the line with $d\circ Z\asymp y$
for $y>0$ and $\bar\partial_\zeta(Z,\widehat N)=O(y^M)$.
By inversion $\bar\partial Z^{-1}=O(y^M)$ with first derivatives
$O(y^{M-1})$. Thus $\widetilde N_\Omega-N_\Omega=O(d)$,
$\bar\partial_0\widetilde N_\Omega=O(d^M)$ and
$\partial_0\bar\partial_0\widetilde N_\Omega=O(d^{M-1})$,
uniformly on smaller patches. Set $K_0=\widetilde N_\Omega Y$.

\begin{lemma}\label{bc:lem:mean}
For each such family of lines and the extension just constructed,
on every sufficiently small coordinate neighborhood $O$ with
closure in the patch we have
\[
 \lim_{L\to\infty}\mathcal A_{\Omega,L}
 \big(\mathbf1_O\,|e^P K_0-U_F(N_D\circ F)|\big)=0.
\]
\end{lemma}

\begin{proof}
Write $J=\det F'$, $W=d|J|^2/v$, $u=d\circ G$ and
$T=s(|\nabla\log u|+|G'|)$. We first show
\begin{equation}\label{bc:eq:trace-weight}
 \mathcal A_{\Omega,L}\big(W+(T\circ F)^2\big)\le C .
\end{equation}
Indeed, under $w=F(z)$ the measure $W\,dV(z)/d$ becomes $dV(w)/s$
and $s\ge\epsilon=c e^{-AL}$ by \eqref{bc:eq:gpower}, giving the
estimate for $W$. Also $dV(z)/d$ becomes comparable to
$q\,dV(w)$, where $H=-\log(-r_\Omega\circ G)$,
$q=|\det G'|^2e^H$ and $r_\Omega$ is a smooth defining function
of $\Omega$ for which $-(-r_\Omega)^\eta$ is plurisubharmonic
near the boundary, as in \cite[Theorem~1]{DF77}. Near $\partial D$,
\[
 \Delta q\ge q\Delta H\ge\eta q|\nabla H|^2,\qquad
 qT^2\le C(q+s^2\Delta q).
\]
Here $-e^{-\eta H}$ is subharmonic, $\log|\det G'|$ harmonic,
$|\nabla(H+\log u)|\le C|G'|$ and $s|G'|\le C$.
Multiply by a nonnegative smooth cutoff $\chi$ equal to one for
$\epsilon<s<s_0$, supported in $\epsilon/2<s<2s_0$, with
$|\Delta(s^2\chi)|\le C$ by scaling the two cutoff factors in
$s/\epsilon$ and $s/s_0$. For each fixed $L$, $s^2\chi$ is
compactly supported in $D$. Thus
\[
 \int_D s^2\chi\Delta q\,dV=\int_D q\Delta(s^2\chi)\,dV
 \le C\int_{s>\epsilon/2}q\,dV.
\]
The integral of $qT^2$ on $\epsilon<s<s_0$ is therefore bounded
by $C\int_{s>\epsilon/2}q\,dV=O(L)$
on changing variables back, since $s>\epsilon/2$ implies
$d\ge c'e^{-AL/b}$ by \eqref{bc:eq:gpower}. The remaining compact
part of $D$ contributes a bounded term.

We claim that
\begin{equation}\label{bc:eq:trace-logs}
 \mathcal A_{\Omega,L}(|\log U_F|+|\log W|)\le C.
\end{equation}
For this purpose it is convenient to consider the single function
\[
 h=\log|J K_0|^2+P+\Psi .
\]
As $K_0F'=\widetilde N_\Omega$, $|F'|\le C/d$ and $|Y|\le C/v$,
$cd\le|K_0|\le C d^{-A}$ and $c d^{An}\le|J|\le C d^{-n}$.
Thus $h=O(1+|\log d|)$. To check that $\Delta_0h\ge-C$,
use a unitary coordinate on each parallel line. Put $b_0=K_0$,
$b_1=\partial_0K_0$, $b_2=\bar\partial_0K_0$ and
$b_{12}=\partial_0\bar\partial_0 K_0$. With the inner product
linear in the first entry, we have
\[
 \begin{aligned}
 \tfrac14\Delta_0\log|b_0|^2
 &=\frac{|b_1|^2+|b_2|^2+2\Re\langle b_{12},b_0\rangle}{|b_0|^2}
   -\frac{|\langle b_1,b_0\rangle+\langle b_0,b_2\rangle|^2}
          {|b_0|^4}\\
 &\ge -2\frac{|b_{12}|}{|b_0|}
       -2\frac{|b_1|\,|b_2|}{|b_0|^2}.
 \end{aligned}
\]
Here $|b_1|\le Cd^{-A-1}$ by Cauchy's estimate for $Y$, and
$|b_2|+|b_{12}|\le Cd^{M-A-1}\le Cd^{A+4}$ by the Taylor
extension and $M>2A+10$. Since $|b_0|\ge cd$, the last line is
bounded below uniformly. Now $\log|J|^2$ is harmonic on the
lines and $\Delta_0(P+\Psi)\ge0$ by \eqref{bc:eq:penergy}.
This proves the asserted lower bound.

Let $\chi\ge0$ be a smooth cutoff supported in the coordinate
patch and equal to one on $O$. For $d>r=e^{-L}$ put
$w=\chi(d\log(d/r)-d+r)$. The function $w$ and its first
derivatives vanish at $d=r$. In fact the scalar function
$B(t)=t\log(t/r)-t+r$ satisfies $B'(t)=\log(t/r)$ and
$B''(t)=1/t$. Thus $0\le w\le CL$ and
$\Delta_0w=\chi|\nabla_0d|^2/d+O(L)$.
In orthogonal coordinates parallel and perpendicular to the
lines, $dV$ is the product of planar area and transverse volume.
On each slice of $\{d>r\}$ the cutoff localizes Green's
identity to the patch. In planar area measure $dA$ this gives
$\int h\Delta_0 w\,dA=\int w\Delta_0h\,dA$. Indeed, the boundary
term $h\,\partial_{\mathbf n}w-w\,\partial_{\mathbf n}h$
vanishes at $d=r$ and the cutoff is supported away from the
edges of the patch. For fixed $r>0$ all integrands are bounded
on this support. Integrating over the transverse parameters gives
\[
 \int_{d>r}\chi|\nabla_0d|^2 h\,\frac{dV}d
 = \int_{d>r}w\Delta_0h\,dV+O(L)\ge-CL,
\]
since $\int |h|\,dV$ is locally bounded up to the boundary.
Now $N_\Omega Y=-(\partial u)\circ F$ gives
$e^P|K_0|\le C U_F(T\circ F)$. Substituting $W=|J|^2e^{-P}U_F$
gives $h\le\log(U_FW)+2\log(T\circ F)+C$. As $U_F\le C$,
\[
 |\log U_F|+|\log W|\le C(1+W+(T\circ F)^2)-h.
\]
Multiply by $\chi|\nabla_0d|^2$ and integrate before using
transversality. The preceding lower bound for the integral of $h$,
\eqref{bc:eq:trace-weight} and a finite covering give
\eqref{bc:eq:trace-logs}. The argument up to this point applies
equally with the domains and mappings interchanged. In particular,
$\mathcal A_{D,L}(|\log U_G|)\le C$ independently of the conclusion
of Lemma~\ref{bc:lem:mean}.

We now put $f=\log U_G$.
Since $V_G=s e^{-f}$ and $|f|=O(1+|\log s|)$ by \eqref{bc:eq:gpower}
and \eqref{bc:eq:gpull}, \eqref{bc:eq:gV} gives
\[
 \begin{aligned}
 s|\nabla f|^2&=\Delta(sf)-(1+f)\Delta s+s\Delta V_G/V_G\\
 &\le\Delta(sf)+C(1+|\log s|+s^{-1+\lambda}).
 \end{aligned}
\]
Integrate against $\chi_L=\chi(\log(1/s)/L)$, where $0\le\chi\le1$
is smooth, equal to one below $1$ and zero above $2$.
For each $L$, $\chi_L$ vanishes near $\partial D$. Its derivatives
are supported where $e^{-2L}<s<e^{-L}$ and satisfy
$|\nabla\chi_L|\le C/(Ls)$ and $|\Delta\chi_L|\le C/(Ls^2)$.
Thus
\[
 \left|\int_D \chi_L\Delta(sf)\,dV\right|
 =\left|\int_D sf\Delta\chi_L\,dV\right|
 \le \frac{C}{L}\int_{e^{-2L}<s<e^{-L}}|f|\,\frac{dV}{s}
 \le C\mathcal A_{D,2L}(|f|)\le C .
\]
The other terms are integrable. Fatou's lemma gives
$\int_D s|\nabla f|^2\,dV<\infty$. The terms in $\Delta(s\chi_L)$
involving derivatives of $\chi_L$ are bounded by $C/(Ls)$ on
the same region. Hence $\|\Delta(s\chi_L)\|_{L^1}\le C$.
Integrating $\Delta|G|^2$ against $s\chi_L$ and using boundedness
of $G$ gives $\int_D s|G'|^2\,dV<\infty$.
By \eqref{bc:eq:gpull} this also yields
$\int_D s|\nabla P_G|^2\,dV<\infty$, since $s^{-1+2\kappa}$
is integrable.
Thus, putting $\mathcal E=s|\nabla\log(u/s)|+s|G'|$ and using
$\log(u/s)=P_G-f$, we get
\[
 \mathcal A_{\Omega,L}\big(W(\mathcal E\circ F)^2\big)
 \le L^{-1}\int_D\mathcal E^2\,\frac{dV}s\le C/L.
\]
On $\{W<L^{-1/2}\}$ the averaging measure is $O(1/\log L)$
by \eqref{bc:eq:trace-logs}. Using $\mathcal E\le T+C$ there and
the preceding estimate elsewhere, Cauchy--Schwarz and
\eqref{bc:eq:trace-weight} give
\[
 \mathcal A_{\Omega,L}(\mathcal E\circ F)
 \le C(\log L)^{-1/2}+CL^{-1/4}=o(1).
\]
Finally, $N_D=-\partial s$ and $e^P=U_F v/d$, whence at $w=F(z)$
\[
 e^P K_0-U_F N_D(w)
 =-U_Fs(w)\partial\log(u/s)(w)+O(U_Fs(w)|G'(w)|).
\]
The lemma now follows from \eqref{bc:eq:gV}.
\end{proof}

\subsection{Reflection on transverse complex lines}
\label{bc:sec:transverse-reflection}

We now associate to each transverse line a scalar function whose
boundary zeros will give a decay estimate for $e^{P_F}$.
Write $P=P_F$, $U=U_F$, $N=N_D\circ F$, $E=4N^*$ and $\Pi=I-EN$.
Use the family of lines, the coordinates $Z$ and the extension
$\widetilde N_\Omega$ constructed in Sect.~\ref{bc:sec:logtrace}.
We suppress composition with $Z$ and work uniformly on smaller
rectangles.

\begin{lemma}
On the above rectangles, uniformly in the line parameters, for
$\kappa=b/8$, $|\xi|=1$ and $\epsilon>0$, we have
\begin{equation}\label{bc:tr:in1}
 \begin{gathered}
 c d^A\le v\le C d^{2\kappa},\qquad U=d e^P/v\le C,\\
 |P|\le C(1+|\log d|),\qquad |D^jP|\le C_j d^{-j}\quad(j=1,2),
 \end{gathered}
\end{equation}
\begin{equation}\label{bc:tr:in2}
 \begin{aligned}
 |Y|&\le C/v,&
 |N_\Omega Y|&\le C_\epsilon d^{1-\epsilon}/v,\\
 |Y\Pi|&\le C/\sqrt v,&
 |N_\Omega Y\Pi|&\le C_\epsilon d^{1-\epsilon}/\sqrt v,
 \end{aligned}
\end{equation}
\begin{equation}\label{bc:tr:in3}
 |F'|\le C/d,\qquad
 |NF'|+|\partial_\xi P-a(F'\xi)|\le C d^{-1+\kappa},
\end{equation}
\begin{equation}\label{bc:tr:in4}
 |\bar\partial_\zeta N-(\bar\partial_\zeta P)N|\le C y^{-1+\kappa}.
\end{equation}
\end{lemma}

\begin{proof}
Indeed \eqref{bc:tr:in1} and \eqref{bc:tr:in3} follow from
\eqref{bc:eq:gpower}, \eqref{bc:eq:gV}, \eqref{bc:eq:gder} and \eqref{bc:eq:gpull}.
For \eqref{bc:tr:in2} apply Cauchy's estimate and \eqref{bc:eq:gnorm} to
$G$ on discs about $F(z)$ of radius $cv$, or $c\sqrt v$ in tangential
directions by Taylor's formula. Put $X=F'Z_\zeta$. On unit tangents
$\bar\partial_\zeta N$ is $O(\sigma(X))+O(y^{M-1})$ by Cauchy--Schwarz
for the tangential Levi form at the nearest boundary point and the
$O(v)$ variation of its coefficients. On $E$ it equals
$\overline{a(X)}+O(y^{M-1})$, proving \eqref{bc:tr:in4} by
\eqref{bc:eq:gder} and \eqref{bc:tr:in3}.
\end{proof}

There is a holomorphic $g$ on the upper rectangle with $|g|\asymp e^P$.
Indeed \eqref{bc:eq:penergy} gives $|\Delta_\zeta P|\le\Delta_\zeta\Psi_1$
with $\Psi_1=\Psi\circ Z+C|\zeta|^2$. The errors in transforming
both Laplacians are $O(y^{M-2})$ by the chain rule, \eqref{bc:eq:gpull}
and Cauchy's estimates for $F$. On a smooth exhaustion let $h_j$
be harmonic with boundary data $P$. Applying the maximum principle
to $\Psi_1\pm(P-h_j)$ gives $|P-h_j|\le2\|\Psi_1\|_\infty$.
For a subsequential harmonic limit $h$ with conjugate $\widetilde h$
take $g=\exp(h+i\widetilde h)$. Set
\[
 \begin{gathered}
 K=g\widetilde N_\Omega Y,\qquad R=g e^{-P}N,\qquad B=K\Pi,\\
 m=KR^*/|R|^2=e^P\widetilde N_\Omega YE,\qquad K=mR+B .
 \end{gathered}
\]
For a smaller real interval $I$ there are heights $y_j\rightarrow0$
such that on almost every line
\begin{equation}\label{bc:tr:trace}
 \int_I |K-UR|(x+iy_j)\,dx\longrightarrow0 .
\end{equation}
Indeed let $H(y)$ denote the integral of $|e^P K_0-UN|$ in $x$
and the line parameters. The coordinate Jacobian is comparable to
one and $d\asymp y$. Thus, for fixed small $y_0$, by
Lemma~\ref{bc:lem:mean} with $L$ replaced by $L+C$,
\[
 \frac1L\int_{e^{-L}}^{y_0} H(y)\,\frac{dy}y\longrightarrow0.
\]
Since $H$ is nonnegative and the logarithmic mean tends to zero,
$\liminf_{y\downarrow0}H(y)=0$. Choose $y_j\downarrow0$ with
$H(y_j)\le2^{-j}$. By Fubini's theorem the sum of the corresponding
integrals in $x$ is finite on almost every line. These heights are
chosen using only the integrand of Lemma~\ref{bc:lem:mean}.
On each such line, $K-UR=ge^{-P}(e^P K_0-UN)$ and $|ge^{-P}|\le C$,
which proves \eqref{bc:tr:trace} without any measurable choice of $g$.

\begin{proposition}\label{bc:tr:prop}
The function $m$ extends jointly continuously in $\zeta$ and the
line parameters up to $I$, with a uniform $C^{\kappa/2}$ estimate in
$\zeta$ and nonnegative real boundary values.
For each compact subset of the boundary patch on which $m\ge a_0>0$
and each $\epsilon>0$, we have $U\ge c_{\epsilon,a_0}d^\epsilon$
in an interior neighborhood of that subset, uniformly over the lines.
If $m(x)=0$ and $p=Z(x)$, then, with $\sigma=\kappa/4$,
\begin{equation}\label{bc:tr:zerobound}
 \begin{aligned}
 e^{P(Z(x+iy))}&\le C y^{1+\sigma},\\
 e^{P_F(p-t\nu_\Omega(p))}&\le C t^{1+\sigma}
 \end{aligned}
\end{equation}
for all sufficiently small $y,t>0$.
\end{proposition}

\begin{proof}
Writing $\bar\partial=\partial/\partial\bar\zeta$, we get from
\eqref{bc:tr:in1}--\eqref{bc:tr:in4}
\begin{equation}\label{bc:tr:first}
 \begin{gathered}
 |R|\asymp1,\quad |\nabla R|\le C/y,\quad
 |\bar\partial R|\le C y^{-1+\kappa},\\
 |K|\le C_\epsilon U y^{-\epsilon},\quad
 |B|\le C_\epsilon y^{\kappa-\epsilon},\quad
 |\bar\partial K|\le C y^5 .
 \end{gathered}
\end{equation}
Indeed $P$ has bounded oscillation on discs of radius $y/2$, so
$|g'|\le C e^P/y$. In estimating $K,B$ the errors from replacing
$\widetilde N_\Omega$ by $N_\Omega$ are respectively $O(U)$ and
$O(U\sqrt v)$ by \eqref{bc:tr:in2}. Since $Y$ is holomorphic before
composition with $Z$, Cauchy's estimate gives $|Y'|\le Cd^{-A-1}$.
Thus $|\bar\partial K|\le C y^{M-A-2}$ with $M>2A+10$ as fixed above.
Differentiation gives
\[
 |R|^2\bar\partial m=(\bar\partial K-m\bar\partial R)R^*
                       +B\bar\partial R^* .
\]
Reflect $m$ by conjugation across $I$. On lines satisfying
\eqref{bc:tr:trace}, $|\bar\partial m|\le C|y|^{-1+\kappa/2}$
distributionally. Indeed take $\epsilon<\kappa/2$ and integrate
by parts on $|y|>y_j$. The jump tends to zero in $L^1$ since
$|m-U|\le C|K-UR|$ and $U$ is real. Variation of the test function
contributes $O(y_j^{1-\epsilon})$.

Recall that the Cauchy transform of a compactly supported function
bounded by $|y|^{-1+\alpha}$ is locally $C^\alpha$, $0<\alpha<1$.
The weight has mass $O(r^{1+\alpha})$ on every disc of radius $r$.
For points distance $t$ apart, summing on dyadic annuli gives
$O(t^\alpha)$ within $2t$ of either point, and likewise outside
using the kernel difference $O(t/r^2)$. For a smooth cutoff $\chi$
the function $\chi m$ is the Cauchy transform of
$\bar\partial(\chi m)$, which satisfies the above bound up to a
constant for $\alpha=\kappa/2$ by \eqref{bc:tr:first} and reflection.
This gives a uniform local $C^{\kappa/2}$ estimate. Hence $m\ge0$
on $I$ by \eqref{bc:tr:trace} and $U\ge0$.
Fix any line in a smaller patch. Approximate its parameter by a
sequence of parameters from the full-measure set above. At positive
heights the values of $m$ converge by the formula
$m=e^P\widetilde N_\Omega YE$, which is independent of $g$.
For any two points of positive height the uniform H\"older estimate
therefore passes to the limiting line. This gives a unique trace with
$|m(x+iy)-m(x)|\le Cy^{\kappa/2}$ uniformly in the parameters.
The trace is a uniform limit of continuous functions of $x$ and the
line parameters, so it is jointly continuous and nonnegative by
density. Thus reflection introduces no jump on any line.
On a compact subset where the trace is at least $a_0$, joint
continuity gives $|m|\ge a_0/2$ in a neighborhood. The uniform
lower bound for $U$ follows from $|K|\ge|mR|$ and \eqref{bc:tr:first}.

Translate a boundary zero to $0$. Let $W=K\wedge R$ denote the
array of two-row minors and extend it by zero below the real axis.
Since $|W|=|B||R|$ tends uniformly to zero, there is no jump in
taking its distributional derivative. Above the axis we have
\[
 |\bar\partial W|\le C(y^5+y^{-1+\kappa}|K|).
\]
Put $\lambda=\kappa/2$, $\beta=2-\kappa/4$. Denote by $\Delta_r$
the disc of radius $r$ about zero. We claim that for $0<r\le r_0$
with $r_0$ small, uniformly in the line and the zero,
\[
 S(r)=\sup_{\Delta_r}|m|+r^{-\lambda}\sup_{\Delta_r}|W|
 \le Cr^\beta .
\]
Indeed, restrict the line parameters and the zeros to a compact
subpatch of the original chart. The set of pairs consisting of a
parameter and a boundary zero is closed there by joint continuity.
A common $r_0>0$ is therefore available after translation, and all
bounds above hold with the same constants on the resulting discs.
Otherwise choose lines, zeros and radii $r_j\to0$ with
$S_j=S(r_j)$, $S_j/r_j^\beta\to\infty$ and
$S(sr_j)\le2s^\beta S_j$ for $1\le s\le r_0/r_j$. Indeed, starting
where $S(r)/r^\beta$ is large, take a radius up to $r_0$ attaining
at least half the supremum on that interval. The radii so chosen
tend to zero since the quotient is uniformly bounded on
$[\epsilon,r_0]$ for every $\epsilon>0$ by \eqref{bc:tr:first} and
the bound for $m$.

Put $m_j=m(r_j\zeta)/S_j$, $W_j=W(r_j\zeta)/(r_j^\lambda S_j)$.
On $\Delta_s$, $s\ge1$ fixed, their suprema are bounded by
$2s^\beta$ and $2s^{\beta+\lambda}$ respectively for large $j$.
Since $|K|\le C(|m|+|W|)$ and $\kappa-\lambda=\lambda$, we have
on $\Delta_s$
\[
 |\bar\partial W_j|\le C_s(r_j^{6-\lambda}/S_j+
                               r_j^\lambda |y|^{-1+\kappa}).
\]
The Cauchy transform estimate with a cutoff in $\Delta_{2s}$ gives
uniform $C^\kappa$ bounds on $\Delta_s$. As $W_j$ vanishes below
the real axis this implies
$|B(r_j\zeta)|/S_j\le C_s r_j^\lambda y^\kappa$ for $y>0$.
Thus the formula for $\bar\partial m$ and reflection give
\[
 |\bar\partial m_j|\le C_s(r_j^6/S_j+r_j^\lambda |y|^{-1+\kappa}).
\]
The same argument gives uniform local $C^\kappa$ bounds for $m_j$.
Pass to a common locally uniformly convergent subsequence.
Both right sides tend to zero in $L^1_{\rm loc}$ since
$6-\lambda>\beta$, so the limits are entire.
The limit of $W_j$ vanishes below, hence everywhere. That of $m_j$
has growth $O((1+|\zeta|)^\beta)$, hence is affine. Being nonnegative
on $\mathbb R$ and zero at $0$, it too vanishes, contradicting
$\sup_{\Delta_1}|m_j|+\sup_{\Delta_1}|W_j|=1$.

Taking $r=2y$ yields $|m(iy)|\le C y^\beta$ and
$|B(iy)|\le C y^{\beta+\lambda}$. Since $KF'=g\widetilde N_\Omega$,
at $iy$ we get from \eqref{bc:tr:in3}
\[
 e^P\le C(|m||RF'|+|B||F'|)
 \le C(y^{\beta-1+\kappa}+y^{\beta+\lambda-1})
 \le Cy^{1+\kappa/4}.
\]
The normal estimate follows from $|\nabla P|\le C/d$ along a path
of length $O(y)$ at depth comparable to $y$ joining the two points.
\end{proof}

\subsection{An estimate for the differential of the inverse mapping}\label{bc:sec:weightedflow}

We continue to write $Y=G'\circ F$ and $P=P_F$.

\begin{proposition}\label{bc:prop:gain}
There exist positive constants $C$ and $\delta$ such that
\[
 e^{P(z)}|Y(z)|\le C d(z)^{-1+\delta},\qquad z\in\Omega .
\]
\end{proposition}

\begin{proof}
Set $X=e^P YE$. By \eqref{bc:tr:in1} and \eqref{bc:tr:in2},
\[
 \begin{gathered}
 e^P Y=XN+e^P Y\Pi,\qquad |X|\le C/d,\\
 e^P|Y\Pi|\le C\sqrt v/d\le C d^{-1+\kappa}.
 \end{gathered}
\]
It suffices to estimate $X$. For this we use the H\"older
continuity of $m=\widetilde N_\Omega X$ on transverse lines. The
point is to associate to the difference of two values of $X$ on
such a line a holomorphic vector along an arbitrary small analytic
disc. We shall then choose the disc so that this vector, suitably
normalized, is its derivative.

On each of finitely many boundary neighborhoods choose a constant
unit vector $\eta$ with $d(z+r\eta)\ge d(z)+r/2$ for small $r>0$.
Fix $z_0$ in a smaller neighborhood, $\ell=d(z_0)$ small, and put
$u=16\ell\eta$, $\Delta_u X(z)=X(z)-X(z+u)$. For
$\ell/2\le d(z)\le3\ell/2$, Proposition~\ref{bc:tr:prop} on the
lines parallel to $\mathbb C\eta$ gives, with $\sigma_0=\kappa/2$,
\begin{equation}\label{bc:fd:norm}
 |N_\Omega(z)\Delta_u X(z)|
 \le C\ell^{\sigma_0}+C\ell\big(|X(z)|+|X(z+u)|\big),
\end{equation}
since both modified conormals differ from $N_\Omega(z)$ by $O(\ell)$.

Let $\gamma$ be holomorphic on $\Delta_R=\{|t|<R\}$, with
$\gamma(0)=z_0$,
\[
 |\gamma(t)-\gamma(t')|\le |t-t'|^{1/2},\qquad
 \ell/2\le d(\gamma(t))\le3\ell/2 .
\]
Take $R\le1$ sufficiently small to stay in the given neighborhood.
We claim that on $\Delta_R$ there is a holomorphic vector $W_\gamma$
such that, writing $z=\gamma(t)$,
\begin{equation}\label{bc:fd:hol}
 \begin{aligned}
 W_\gamma(t)&=c_\gamma(t)\Delta_u X(z)+\mathcal R(t),\\
 \ell|\mathcal R(t)|+|N_\Omega(z)\mathcal R(t)|&\le C\ell^{\lambda_0},
 \qquad \lambda_0>0,
 \end{aligned}
\end{equation}
where $c_\gamma(0)=1$, $|c_\gamma|\le C$ and the estimates are
uniform in $\gamma,R,\ell$. Notice that the scalar function
$c_\gamma$ need not be holomorphic. It is important here that
the estimate for the normal component of the error is better than
that for the error itself by a factor of $\ell$.

Write $Z_j=z+ju$, $h_j=F(Z_j)$, $n_j=N_D(h_j)$, $a_j=a(h_j')$,
$P_j=P(Z_j)$ and $Y_j=Y(Z_j)$ for $j=0,1$. To compare the two
discs and estimate $P_0$, consider
\[
 h(r,t)=F(z+r e),\qquad e=\eta\ \text{or}\ \mathbf n(z),\qquad
 0\le r\le r_0 .
\]
Put $\tau=R-|t|$, $p=\ell+r$,
$B_p=\min\{\tau^{-1},p^{-1}\tau^{-1/2}\}$ and
$[V]_p=|V|+p^{-b/4}\sigma(V)$. For either real coordinate $x$ of $t$,
\[
 [h_r]_p\le C/p,\qquad [h_x]_p\le C B_p .
\]
Indeed, $|\gamma'|\le C\tau^{-1/2}$ by Cauchy's formula.
Thus \eqref{bc:eq:gder} gives the first estimate and the second
bound in the minimum. For the first bound, freeze $e$ at $t$
and apply Cauchy's estimate and \eqref{bc:eq:gnorm} to
$F(\gamma(\zeta)+r e)$ on $|\zeta-t|<\tau/2$. Shrinking the
neighborhood if necessary, $e$ points uniformly inward at all
$\gamma(\zeta)$, so that $d(\gamma(\zeta)+r e)\asymp p$. By
\eqref{bc:eq:gpower} the distance of the image to $\partial D$ is
at most $Cp^b$. The term omitted in fixing $e$ satisfies
$[rF'e_x]_p\le Crp^{-1}\tau^{-1/2}\le C\tau^{-1}$ by
\eqref{bc:eq:gder}.

By \eqref{bc:eq:gcurv}, $|d\alpha_D(h_x,h_r)|\le Cp^{-1+b/4}B_p$.
Put $S_0=(P_0)_{\bar t}-\overline{a_0}$. For $e=\mathbf n(z)$
the differentiation formula for $P$ gives
\begin{equation}\label{bc:eq:errpot27}
 |S_0|\le C\tau^{-1/2}+C\int_0^{r_0}p^{-1+b/4}B_p\,dr
 \le C'\tau^{-1+b/8},
\end{equation}
where the first term comes from the endpoint $r=r_0$ and the
last inequality follows on splitting at $p=\sqrt\tau$.
For $e=\eta$ put
$I=\int_0^{16\ell}\alpha_D(h_r)\,dr$. Then $|I|\le C$ and
\[
 \begin{aligned}
 I&=P_1-P_0+O(\ell^\kappa),\\
 I_{\bar t}&=\overline{a_1}-\overline{a_0}+O(\ell^\kappa B_\ell),\\
 (n_j)_{\bar t}&=\overline{a_j}n_j+O(\ell^\kappa B_\ell).
 \end{aligned}
\]
Indeed, integrate \eqref{bc:eq:gpull} over the segment to obtain
the first equality. Differentiating $I$ in the two real directions
gives the difference of the endpoint terms in the second equality.
The remaining integral is $O(\ell^{b/4}B_\ell)$ by the same
curvature estimate, since $p\asymp\ell$ throughout this segment.
For the third equality use the estimate of the Levi form in the
proof of \eqref{bc:tr:in4}. Here
$\sigma(h_j')\le C\ell^{b/4}B_\ell$ by the estimate for $h_x$
with $e=\eta$, so the fixed $\kappa=b/8$ suffices.

For the Cauchy--Green operator $\mathcal D$ on $\Delta_R$ with
kernel $1/(\pi(t-\zeta))$ we have
\begin{equation}\label{bc:eq:green27}
 \bar\partial\mathcal D f=f,\qquad
 \|\mathcal D f\|_\infty\le C_\beta\|\tau^{1-\beta} f\|_\infty,
 \quad 0<\beta<1 .
\end{equation}
Indeed, the integral of $\tau^{-1+\beta}$ over any disc of radius
$s$ intersected with $\Delta_R$ is $O_\beta(s^{1+\beta})$,
by integrating over arcs of length $O(s)$ where $\tau<s$ and
using $\tau\ge s$ elsewhere. Sum over dyadic annuli about $t$.

Put $Q=P_0-\mathcal D S_0$. Then $Q=P_0+O(1)$,
$Q_{\bar t}=\overline{a_0}$ and
\[
 |\Delta\Re Q|\le4|\partial_t\overline{a_0}|
 \le C|h_0'|^2=\tfrac C4\Delta|h_0|^2 .
\]
Hence there is a holomorphic $H$ with $|\Re(H-Q)|\le C$.
Indeed, by comparison with $C|h_0|^2$ the harmonic extensions
of $\Re Q$ from concentric circles differ from $\Re Q$ by a
uniformly bounded amount. Take a locally uniform subsequential
limit as the radii increase to $R$ and adjoin a harmonic conjugate.
This choice is made for each individual disc. Only the bounds
in \eqref{bc:fd:vel} will be used in making a continuous selection.

Write $\chi=e^{H-Q}$, $\lambda=e^H$. Since $|\chi|\asymp1$ and
$\chi_{\bar t}=-\overline{a_0}\chi$, the $\bar\partial$ derivatives
of $\chi n_0$ and $\chi e^{-I}n_1$ are
$O(\ell^\kappa B_\ell)=O(\ell^{\kappa/2}\tau^{-1+\kappa/4})$
by taking the geometric mean of the two bounds for $B_\ell$
with exponents $1-\kappa/2$ and $\kappa/2$, respectively. Hence
subtracting the Cauchy--Green integrals of these derivatives
and using \eqref{bc:eq:green27}, we obtain holomorphic rows
\[
 b_j=\chi e^{P_0-P_j}n_j+O(\ell^{\kappa/2}).
\]
With the constant columns $f_j=E_D(h_j(0))/2$, set
\[
 W=\lambda\big((b_1 f_1)Y_0 f_0-(b_0 f_0)Y_1 f_1\big).
\]
Notice that $W$ is holomorphic. Inserting
$Y_j=e^{-P_j}X(Z_j)n_j+Y_j\Pi(Z_j)$, we see that the coefficients
of $X(Z_0)$ and $-X(Z_1)$ in the principal terms are the same.
Their common value is
\[
 c=\lambda\chi e^{-P_1}(n_0 f_0)(n_1 f_1).
\]
Clearly $|c|\le C$, $|c(0)|\ge c_*>0$, since $|\lambda|\asymp
e^{P_0}\asymp e^{P_1}$ and $n_j(0)f_j=1/2$. By \eqref{bc:tr:in2},
\[
 \begin{aligned}
 e^{P_j}\big(\ell^{\kappa/2}|Y_j|+|Y_j\Pi(Z_j)|\big)
 &\le C\ell^{-1+\kappa/2},\\
 e^{P_j}\big(\ell^{\kappa/2}|N_\Omega(z)Y_j|
       +|N_\Omega(z)Y_j\Pi(Z_j)|\big)
 &\le C_\epsilon\ell^{\kappa/2-\epsilon},
 \end{aligned}
\]
using $N_\Omega(z)-N_\Omega(Z_j)=O(\ell)$. These bound respectively
the error and its normal component up to constant factors. Dividing
by $c(0)$ proves \eqref{bc:fd:hol} with $\epsilon=\lambda_0=\kappa/4$.

We next explain the role of the weight used below. A disc with a
tangential derivative of fixed size can lie in a thin collar near a
flat boundary piece. The condition \eqref{bc:fd:norm} also controls
what happens as the tangent spaces change. For instance, consider
just the size model $X(z)=v_0/d(z)$ with $v_0$ constant and tangent
on a flat piece. For $d(z)=\ell$ and $d(z+u)\ge9\ell$,
\[
 |N_\Omega(z)\Delta_uX(z)|\ge
 \frac{8}{9\ell}|N_\Omega(z)v_0|.
\]
The right side of \eqref{bc:fd:norm} stays bounded for this model,
so the estimate fails on approach to any nearby boundary point
where $v_0$ is no longer tangent. In the proof we use a strictly
plurisubharmonic quadratic weight to obtain a contradiction even
when the maximizing points approach a flat piece.

Fix $0<\delta<\min\{1/4,\sigma_0,\lambda_0\}$. Suppose that
$d^{1-\delta}|X|$ is unbounded. For $A_0>0$ and small fixed $d_*>0$
put
\[
 M_k=\max_{2^{-k}\le d\le d_*} e^{A_0|z|^2}d^{1-\delta}|X|,
 \qquad K(z)=M_ke^{-A_0|z|^2}.
\]
Since $M_k\to\infty$ and $M_k\le C_{A_0}2^{k\delta}$,
$M_{k+1}\le2M_k$ for infinitely many $k$. Take $z_0$ maximizing
$M_k$ for such $k$. Then $\ell\to0$, $\inf K\to\infty$ and
$K(z+u)/K(z)\to1$ uniformly for fixed $A_0$. For
$\ell/2\le d(z)\le3\ell/2$, both $z$ and $z+u$ belong to the set
over which $M_{k+1}$ is taken, provided $k$ is large. Thus
\[
 |X(z)|+|X(z+u)|\le C K(z)\ell^{-1+\delta}.
\]
Since $d(z_0+u)\ge9\ell$, the ratio $|X(z_0+u)|/|X(z_0)|$
is at most $(2+o(1))9^{-1+\delta}<1/2$. Put
\[
 V_\gamma=\frac{\ell^{1-\delta}}{K(z_0)}
 e^{2A_0\langle z-z_0,z_0\rangle} W_\gamma,\qquad
 v_*=\frac{\ell^{1-\delta}}{K(z_0)}\Delta_u X(z_0),
\]
with the inner product linear in the first entry. Then $|v_*|\ge1/2$.
The holomorphic exponential cancels exactly the linear part of
the quadratic weight at $z_0$, since
\[
 \left|e^{2A_0\langle z-z_0,z_0\rangle}\right|
 \frac{K(z)}{K(z_0)}=e^{-A_0|z-z_0|^2}.
\]
Thus every displacement from $z_0$ contributes a negative
quadratic term to the bound for $\log|V_\gamma|$, including
displacements in Levi-null directions. Hence \eqref{bc:fd:norm} and \eqref{bc:fd:hol}
give, for large $k$ and $C_*$ independent of $A_0,R,k$,
\begin{equation}\label{bc:fd:vel}
 \begin{aligned}
 |V_\gamma|&\le C_*e^{-A_0|z-z_0|^2},\\
 |N_\Omega(z)V_\gamma|&\le C_*\ell,\qquad |V_\gamma(0)-v_*|\le1/8 .
 \end{aligned}
\end{equation}

Indeed, apart from a term of order $O(\ell)$, the estimate of
the normal component involves only a term bounded by
$C\ell^{1-\delta}(\ell^{\sigma_0}+\ell^{\lambda_0})/K(z)$.

For clarity, the estimate of $|X(z)|+|X(z+u)|$ uses only
$M_{k+1}/M_k\le2$, the depth bounds and $K(z+u)/K(z)\le2$.
For each fixed $A_0$ we may also impose $\inf K\ge1$ and make the
error at the origin at most $1/8$ by increasing $k$. Thus $C_*$
can be fixed independently of $A_0$, even though the threshold
for $k$ depends on $A_0$.

It remains to find a disc satisfying $\gamma'=V_\gamma$.
Take $C_0=2C_*$ and fix $R$ so small that
$C_0\sqrt{2R}\le1$, $2C_0R<1/4$ and $B(z_0,C_0R)$ lies in the
coordinate patch and the two-sided collar of $\partial\Omega$.
The finite covering by smaller patches allows this choice
independently of $A_0$. With $r=R/2$, fix
$A_0>16\log(4C_0)/r^2$, and then take $k$ sufficiently large
among the indices with $M_{k+1}\le2M_k$. The threshold for $k$
may depend on $A_0$.

Let $\mathcal C$ be the set of continuous maps of
$\overline{\Delta_R}$ into $\mathbb C^n$, holomorphic on $\Delta_R$,
centered at $z_0$ and of Lipschitz constant at most $C_0$.
It is convex and compact in the uniform topology by the
Arzel\`a--Ascoli theorem. All its elements satisfy our H\"older bound.
Throughout the collar let $d$ be the signed distance, positive in
$\Omega$ and negative outside $\overline\Omega$. Thus
$m(\gamma)=\|d\circ\gamma-\ell\|_\infty/\ell$ is defined and
continuous on all of $\mathcal C$. The closed subset
$\mathcal C_1=\{\gamma\in\mathcal C:m(\gamma)\le1/2\}$ is compact
and consists of discs to which \eqref{bc:fd:vel} applies.

For each $\gamma\in\mathcal C_1$ keep one choice of $V_\gamma$
fixed. It still satisfies \eqref{bc:fd:vel} with $C_*$ replaced by
$C_0$ for all discs in a relative neighborhood of $\gamma$.
Indeed, the exponential has a positive uniform lower bound for
fixed $A_0$. For the normal estimate the additional allowance is
$C_*\ell>0$, and $N_\Omega$ is uniformly continuous on the patch.
The condition at the origin is independent of the disc. The sizes
of these neighborhoods may depend on $\ell$. Take a finite subcover
with fields $V_1,\ldots,V_m$ and a subordinate continuous partition of
unity $\omega_1,\ldots,\omega_m$ on $\mathcal C_1$. Redefine
$V_\gamma=\sum_i\omega_i(\gamma)V_i$. All three inequalities are
preserved with $C_0$ by convexity. This selection is continuous
in $H^\infty(\Delta_R)$, without any continuous choice of the
harmonic limits used to construct the individual fields.

Take $\theta$ continuous between zero and one, equal to one on
$[0,1/4]$ and zero on $[1/2,\infty)$. Define on $\mathcal C_1$
\[
 \gamma\longmapsto z_0+\theta(m(\gamma))\int_0^t V_\gamma(\zeta)\,d\zeta
\]
and take the constant disc $z_0$ elsewhere in $\mathcal C$.
The primitives extend to the closed disc with Lipschitz constant at
most $C_0$ and depend continuously on the integrand in the uniform
norm. Their norms are at most $C_0R$, so the map is continuous
also at $m(\gamma)=1/2$. This continuous self-map of $\mathcal C$
has a fixed point by Schauder's theorem.
At a fixed point $\theta$ cannot vanish, since
otherwise the disc would be constant and $m(\gamma)=0$.
Integration along radii using
\eqref{bc:fd:vel} gives $m(\gamma)\le2C_0R<1/4$. Thus
$\gamma'=V_\gamma$ and $|\gamma'(0)|\ge1/4$. For $r=R/2$,
subharmonicity of $\log|\gamma'|$ and Parseval's identity give
\[
 \begin{aligned}
 -\log4&\le\log C_0-\frac{A_0}{2\pi}\int_0^{2\pi}
             |\gamma(re^{i\vartheta})-z_0|^2\,d\vartheta\\
 &\le\log C_0-A_0r^2/16 .
 \end{aligned}
\]
This is impossible for $A_0>16\log(4C_0)/r^2$, since $C_0,R$
are independent of $A_0$.
\end{proof}

\subsection{Limits along the inward normals}\label{bc:sec:sets}

By Proposition~\ref{bc:prop:gain}, the function
$m_F^0=e^{P_F}N_\Omega YE$ differs from $m$ by $O(d^\delta)$,
since $\widetilde N_\Omega-N_\Omega=O(d)$. Hence, by
Proposition~\ref{bc:tr:prop}, $m_F^0$ has a continuous nonnegative
trace on $\partial\Omega$. Denote its zero set by $B_\Omega$.
Define $B_D$ similarly with $G$ in place of $F$.

For $p\in B_\Omega$ write $z_p(t)=p-t\nu_\Omega(p)$. By
\eqref{bc:tr:zerobound} and the integrability of the error in
\eqref{bc:eq:gpull}, for $0<t<t_0$ with $t_0$ small and fixed,
\begin{equation}\label{bc:LS:radial}
 \begin{aligned}
 R_F(p,t)&:=\int_t^{t_0}(F\circ z_p)^*\alpha_D\\
 &=P_F(z_p(t_0))-P_F(z_p(t))+O(1)\\
 &\ge(1+\epsilon_0)\log(1/t)-C
 \end{aligned}
\end{equation}
for some $\epsilon_0>0$. In particular, $F(z_p(t))$ cannot have
a limit $a$ as $t\to0$. Indeed the constant form $\alpha_D(a)$
contributes a bounded endpoint difference to the integral.
The remaining integrand is $o(1)/t$ since $|F'|\le C/d$, giving
$R_F(p,t)=o(\log(1/t))$, a contradiction.

Now let $z_j\to p\in\partial\Omega$ and $w_j=F(z_j)\to q\in\partial D$.
Suppose $p\notin B_\Omega$. For $z=G(w)\in B(p,r)$, $r$ small,
Propositions~\ref{bc:tr:prop} and~\ref{bc:prop:gain} give
$U_F(z)\ge c d(z)^{\delta/2}$ and hence, by \eqref{bc:eq:gpower},
\begin{equation}\label{bc:ls:holder}
 s(w)|G'(w)|=\frac{d(z)e^{P_F(z)}|Y(z)|}{U_F(z)}
 \le C d(z)^{\delta/2}\le C' s(w)^\gamma
\end{equation}
for some $0<\gamma<1$. Write $w_j=q_j-t_j\nu_D(q_j)$ with
$q_j\in\partial D$ nearest to $w_j$. Integrating \eqref{bc:ls:holder}
along this normal from $t_j$ to $t$ gives
\[
 |G(q_j-t\nu_D(q_j))-z_j|\le C t^\gamma .
\]
Indeed for large $j$ and $t_j\le t\le t_1$ with $Ct_1^\gamma<r/2$,
the image cannot first leave $B(p,r)$ by this very estimate.
Letting $j\to\infty$ and then $t\to0$, we see that $G$ has normal
limit $p$ at $q$. Thus $q\notin B_D$ by \eqref{bc:LS:radial} for $G$.

By symmetry, $p\in B_\Omega$ if and only if $q\in B_D$.
Properness and compactness imply that the sets are either both
empty or both nonempty. In the latter case, for any sequence in $\Omega$,
\begin{equation}\label{bc:ls:correspondence}
 \operatorname{dist}(z_j,B_\Omega)\to0\quad\Longleftrightarrow\quad
 \operatorname{dist}(F(z_j),B_D)\to0 .
\end{equation}
More precisely, for every $\epsilon>0$ there is $\delta_0>0$
such that $\operatorname{dist}(z,B_\Omega)<\delta_0$ implies
$\operatorname{dist}(F(z),B_D)<\epsilon$, and likewise for $G$.
Otherwise a sequence of violating pairs has a subsequence converging
to a boundary pair in the closed graph, contrary to the equivalence
just proved. Thus \eqref{bc:ls:correspondence} applies uniformly to
families of points, even when their parameter sets vary with $L$.

If either mapping has limits along all inward normals, both sets
are empty. Whenever both sets are empty, a finite covering gives
\eqref{bc:ls:holder}
throughout $D$ and likewise for $F$. In a flattened boundary chart
join two nearby points by vertical segments and a horizontal segment
at the larger height plus their distance. Since height is comparable
to boundary distance, integration gives the H\"older estimate.
The extensions are inverse by continuity, proving Theorem~\ref{bc:main2}
in this case.

\subsection{Holomorphic mappings of a strip}\label{bc:sec:longstrips}

It remains to exclude the case where both sets are nonempty. By
our initial choice $1/A\le b$, \eqref{bc:eq:gpower} gives
\begin{equation}\label{bc:LS:powers}
 c d^A\le s\circ F\le C d^{1/A}
\end{equation}
and likewise for $G$. Write $S=\{|\Im\zeta|<\pi/2\}$. Let $L$
tend to infinity along any sequence. For compact real intervals
$I=I_L$ of length at most $C_0L$, with $C_0>0$ fixed, consider
holomorphic mappings $k=k_L$ defined on
\[
 Q(I,\sigma,R)=\{\zeta:|\Im\zeta|<\sigma,\ \operatorname{dist}(\Re\zeta,I)<R\}
\]
for each fixed $0<\sigma<\pi/2$, $R>0$ and all sufficiently large
$L$. Estimates on such rectangles may thus be obtained by first
taking a slightly larger one. We allow $k$ to map into either
boundary, or into the corresponding domain with boundary distance
$\delta$ satisfying
\begin{equation}\label{bc:LS:thin}
 e^{-CL}\le v:=\delta\circ k\le e^{-cL}.
\end{equation}
Here and below a fixed rectangle means that $\sigma$ and $R$
are fixed, while $I_L$ may vary. Constants and positive exponential
rates may depend on the family and on $\sigma,R$, but are independent
of $L$ on each such rectangle. In estimates over $[u,w]\subset I_L$,
the term $o(L)$ is bounded in modulus by $\epsilon_L L$ for some
$\epsilon_L\to0$ independent of the endpoints. The family may depend
on auxiliary parameters, such as $\tau$ and $\eta$ below, which
are held fixed as $L\to\infty$. These conventions apply also to
families defined only along a subsequence. In particular, when
we construct a new family on subintervals of $I_L$, we verify
its hypotheses for each fixed $\sigma,R$ and then apply the estimates
to this family. Its error function $\epsilon_L$ may change.

We suppress subscripts on the associated forms.
\begin{lemma}
For the above mappings, on every fixed rectangle, with $n_k=N\circ k$
and some $c'>0$, we have in $C^1$
\begin{equation}\label{bc:LS:curv}
 d(k^*\alpha)=O(e^{-c'L}),\qquad
 \bar\partial n_k=\overline{k^*a}\,n_k+O(e^{-c'L}).
\end{equation}
Both errors vanish for boundary mappings. The same estimates hold
on products of two such rectangles under the corresponding hypotheses.
\end{lemma}

\begin{proof}
Indeed for $X$ the image of a unit vector, $|X|\le C$ by Cauchy's
estimate and $\sigma(X)$ is exponentially small by \eqref{bc:eq:gnorm}
on fixed discs. Apply \eqref{bc:eq:gcurv} and the tangential Levi
form estimate in the proof of \eqref{bc:tr:in4}. In the boundary case
$NX=\mathcal L_\rho(X,X)=0$, so both errors vanish. These arguments work
also on products of rectangles, using \eqref{bc:eq:gcurv} on
pairs of image vectors for the mixed terms. On a slightly larger
fixed rectangle all second derivatives of the error coefficients
are uniformly bounded by Cauchy's estimates and smoothness.
Interpolation on balls of fixed radius, using second derivatives in
the estimate used for \eqref{bc:eq:gnorm}, gives first derivatives
of order $O(e^{-c'L/2})$ from an $O(e^{-c'L})$ bound. Renaming
this positive rate gives \eqref{bc:LS:curv} in $C^1$.
\end{proof}

From a chosen point of $I$ integrate $k^*\alpha$ first along the
real axis and then vertically to $\zeta$, obtaining $\phi=\phi_k$.
Use the same base point for all rectangles at a given $L$.
Writing $k^*\alpha=P_1\,dx+P_2\,dy$ for $\zeta=x+iy$, we have
\[
 \phi_y=P_2,\qquad
 \phi_x-P_1=\int_0^y(\partial_xP_2-\partial_yP_1)(x,t)\,dt .
\]
The vertical length is bounded, so \eqref{bc:LS:curv} gives
$d\phi-k^*\alpha=O(e^{-c'L})$ in $C^1$ and $|\nabla\phi|\le C$.

\begin{lemma}
For each interior family satisfying \eqref{bc:LS:thin}, uniformly
for $[u,w]\subset I$,
\begin{equation}\label{bc:st:one}
 \left|\log\frac{v(w)}{v(u)}-\int_u^w k^*\alpha\right|
 \le w-u+o(L).
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<\sigma<\pi/2$ and use a slightly wider rectangle with
horizontal margin greater than two. On discs of fixed radius,
rescaled to the unit disc, \eqref{bc:LS:thin} provides the two
powers of $t=e^{-L}$ in Lemma~\ref{bc:lem:discV}. The preceding
$C^1$ estimate gives the two error bounds in that lemma. Hence,
for $V=ve^{-\phi}$,
$\Delta V\le C_\sigma e^{-c_\sigma L}V$ with $c_\sigma>0$.
A chain of discs in \eqref{bc:eq:discratio}, of length bounded
in terms of $\sigma$ alone, gives
$V(u+iy)\ge c_\sigma(1+L)^{-M_\sigma}V(u)$ for $|y|\le\sigma$,
using $|\log v|=O(L)$ and the gradient bound for $\phi$.
Put $b_\sigma=\pi/(2\sigma)$ and
$\lambda=(b_\sigma^2+C_\sigma e^{-c_\sigma L})^{1/2}$.
On $[u,w+1]\times[-\sigma,\sigma]$ compare $V$ with
\[
 c_\sigma(1+L)^{-M_\sigma}V(u)\cos(b_\sigma y)
 \frac{\sinh(\lambda(w+1-x))}{\sinh(\lambda(w+1-u))}.
\]
This function is annihilated by $\Delta-C_\sigma e^{-c_\sigma L}$
and bounded above by $V$ on the boundary. At $w$ the comparison
gives
\[
 \frac{V(w)}{V(u)}\ge c_\sigma(1+L)^{-M_\sigma}
 \frac{\sinh\lambda}{\sinh(\lambda(w+1-u))}
 \ge c'_\sigma(1+L)^{-M_\sigma}e^{-\lambda(w-u)} .
\]
The reversed comparison on $[u-1,w]\times[-\sigma,\sigma]$
gives the same bound for $V(u)/V(w)$. All constants here are
independent of $[u,w]$. Since $\lambda-b_\sigma=O_\sigma(e^{-c_\sigma L})$
and $w-u\le C_0L$, we obtain
\[
 \limsup_{L\to\infty}\frac1L\sup_{[u,w]\subset I_L}
 \left(\left|\log\frac{V(w)}{V(u)}\right|-(w-u)\right)
 \le C_0(b_\sigma-1).
\]
Now let $\sigma\uparrow\pi/2$. Since $\phi(w)-\phi(u)=\int_u^w k^*\alpha$,
this proves \eqref{bc:st:one}.
\end{proof}

\begin{lemma}
For each of the above families there is a single sequence of
holomorphic columns $V_k$, defined eventually on every fixed
rectangle, satisfying there uniformly
\begin{equation}\label{bc:LS:frame}
 n_k V_k=e^\phi(1+o(1)),\qquad |V_k|\le e^{\phi+o(L)} .
\end{equation}
For mappings into the boundary we shall have $n_kV_k=e^\phi$.
If $0\in I$, we prescribe also $V_k(0)=e^{\phi(0)}E(k(0))$ in this case.
\end{lemma}

\begin{proof}

On the rectangle take the area integral operator $\mathcal D$
with kernel $\exp(-(\zeta-w)^2)/(\pi(\zeta-w))$. Then
$\bar\partial\mathcal D f=f$, since the difference from the Cauchy
kernel is entire. Fix $\sigma,R$ and let $|\nabla\phi|\le M_{\sigma,R}$.
For $j=-1,2$ and $z=\zeta-w$, the absolute value of the kernel
multiplied by $e^{j(\phi(w)-\phi(\zeta))}$ is bounded by
\[
 \frac{\exp(4\sigma^2-(\Re z)^2+2M_{\sigma,R}|z|)}{\pi |z|}.
\]
This is integrable on $|\Im z|<2\sigma$ independently of $|I_L|$.
Thus $\|e^{-j\phi}\mathcal D f\|_\infty\le
C_{\sigma,R}\|e^{-j\phi}f\|_\infty$.
If $0\in I$, normalize $\mathcal D f$ to vanish at zero by
subtracting $(\mathcal D f)(0)e^{-\zeta^2}$. The same estimate
holds since $|\phi(\zeta)-\phi(0)|\le M_{\sigma,R}|\zeta|$.
Use this normalization in each entry. Put
\[
 A_1=e^{-\phi}n_k,\quad A_0=A_1-\mathcal D\bar\partial A_1,\quad
 U=\frac{e^\phi(E\circ k)}{A_0 e^\phi(E\circ k)} .
\]
By \eqref{bc:LS:curv}, $A_0=A_1+O(e^{-\phi-c'L})$, so the denominator
is $1+O(e^{-c'L})$. Thus $A_0U=1$ and $|U|+|\bar\partial U|\le Ce^\phi$
by holomorphicity of $A_0$.
Set
\[
 T=\mathcal D\big((\bar\partial U)U^{\mathsf t}
                  -U(\bar\partial U)^{\mathsf t}\big),\qquad
 V_k=U-TA_0^{\mathsf t}.
\]
Since $A_0\bar\partial U=0$, we have $\bar\partial V_k=0$.
Skew-symmetry gives $A_0V_k=1$ and the estimates give $|V_k|\le Ce^\phi$.
In fact $|T|\le C_{\sigma,R}e^{2\phi}$ by the estimate for $j=2$,
and the estimate for $j=-1$ gives
\[
 |e^{-\phi}n_kV_k-1|=|(A_1-A_0)V_k|\le C_{\sigma,R}e^{-c'L}.
\]
For boundary mappings $d\phi=k^*\alpha$ exactly and
$\bar\partial n_k=\overline{k^*a}\,n_k$, so
$\bar\partial A_1=0$. Hence $A_0=A_1$ and $n_kV_k=e^\phi$.
When $0\in I$, the normalization gives $T(0)=0$ and therefore
$V_k(0)=U(0)=e^{\phi(0)}E(k(0))$ in the boundary case.

Choose $\sigma_j\uparrow\pi/2$ and $R_j\uparrow\infty$. On the
$j$th rectangle the bounds just obtained are $|V_k|\le C_j e^\phi$
and $|e^{-\phi}n_kV_k-1|\le C_j e^{-c_jL}$ for all sufficiently
large $L$, with $c_j>0$. Choose strictly increasing thresholds
$L_j\to\infty$ so that for $L\ge L_j$ the construction is available
there, $C_j\le e^{L/j}$ and $C_j e^{-c_jL}\le1/j$.
For $L_j\le L<L_{j+1}$ use the $j$th construction. Every fixed
rectangle is eventually included, which proves \eqref{bc:LS:frame}
while preserving both exact boundary identities.
\end{proof}

\subsection{Proof of Theorem~\ref{bc:main2}}

Suppose $B_\Omega$ and $B_D$ are nonempty. For holomorphic mappings
$h$ of $S$ into either set, write
\[
 f_h(t)=\int_0^t h^*\alpha,\qquad
 a_*=\max_h\inf_{t>0} f_h(t)/t .
\]
The two families are compact by Montel's theorem and the infimum
is upper semicontinuous since the derivatives converge on compact
subsets. Constant mappings and Cauchy's estimates give $0\le a_*<\infty$.

\begin{lemma}
Let $k=k_L$ be a family as in Sect.~\ref{bc:sec:longstrips}
approaching the corresponding zero set uniformly on each fixed
rectangle. Then, uniformly for $[u,w]\subset I_L$,
\begin{equation}\label{bc:st:speed}
 \left|\int_u^w k^*\alpha\right|\le a_*(w-u)+o(L),\qquad [u,w]\subset I .
\end{equation}
For interior mappings we also have, uniformly on these subintervals,
\begin{equation}\label{bc:st:two}
 |\log(v(w)/v(u))|\le(1+a_*)(w-u)+o(L).
\end{equation}
\end{lemma}

\begin{proof}
If \eqref{bc:st:speed} fails, choose a sequence of violating
subintervals $[u_L,w_L]$ and a fixed $\epsilon>0$.
By precomposing with $\zeta\mapsto u_L+\zeta$ or
$\zeta\mapsto w_L-\zeta$, choose the orientation so that the
resulting map $k$ satisfies, with $d_L=w_L-u_L\le C_0 L$,
\[
 f_k(d_L)-a_*d_L\ge\epsilon L .
\]
Minimize $g_L(t)=f_k(t)-(a_*+\epsilon/(2C_0))t$ on $[0,d_L]$,
say at $t_L$. Since $g_L(0)=0$ and $g_L(d_L)\ge\epsilon L/2$,
the uniform derivative bound from Cauchy's estimate implies
$d_L-t_L\ge cL$. The translated maps $k(t_L+\zeta)$ are eventually
defined on every compact subset of $S$, since the horizontal
margins $R$ can be arbitrarily large. A subsequence converges
there locally uniformly to a holomorphic map $h$ into the zero
set by the assumed uniform approach. For each fixed $t>0$,
$g_L(t_L+t)\ge g_L(t_L)$ for large $L$. Passing to the limit
in the integrals gives $f_h(t)\ge(a_*+\epsilon/(2C_0))t$ for every
$t>0$, a contradiction. Combining \eqref{bc:st:speed} with
\eqref{bc:st:one} gives \eqref{bc:st:two}.
\end{proof}

\begin{proposition}\label{bc:prop:normal-lower}
Suppose both zero sets are nonempty. Fix a maximizer $h$ in the
definition of $a_*$. Interchanging the two domains if necessary,
assume $h(S)\subset B_\Omega$ and put $p=h(0)$. Then for every
$\epsilon>0$ there exist $c_\epsilon,t_\epsilon>0$ such that
\[
 e^{P_F(p-t\nu_\Omega(p))}\ge c_\epsilon t^{1+\epsilon}
 \qquad (0<t<t_\epsilon).
\]
\end{proposition}

\begin{proof}
For real $L$ sufficiently large write
\[
 S_L=-\log s(F(z_p(2e^{-L}))),\quad R_L=R_F(p,2e^{-L}),\quad W_L=S_L-R_L .
\]
Both $S_L$ and $R_L$ are $O(L)$ by \eqref{bc:LS:powers} and
$|F'|\le C/d$, respectively. By the identity in
\eqref{bc:LS:radial}, $P_F(z_p(2e^{-L}))=-R_L+O(1)$.
It suffices to prove $\limsup_{L\to\infty}R_L/L\le1$.

\smallskip
\noindent\emph{The case $a_*=0$.}
Fix $0<\tau<1$ and use the complexified normal
\[
 b_L(\zeta)=p-2e^{\zeta-L}\nu_\Omega(p),\qquad
 k_L=F\circ b_L,\qquad I_L=[0,(1-\tau)L].
\]
On every fixed rectangle $Q(I_L,\sigma,R)$, Taylor's formula gives
\[
 d(b_L(\zeta))=2e^{\Re\zeta-L}\cos(\Im\zeta)
                +O(e^{2(\Re\zeta-L)})\asymp e^{\Re\zeta-L}.
\]
In particular $b_L$ takes values in $\Omega$ and tends uniformly
to $p$ there. By \eqref{bc:LS:powers} and
\eqref{bc:ls:correspondence}, $k_L$ satisfies
\eqref{bc:LS:thin} and approaches $B_D$ uniformly on these rectangles.
Using \eqref{bc:st:speed} on $I_L$ gives
\[
 R_L-R_{\tau L}=\int_0^{(1-\tau)L} k_L^*\alpha_D=o(L).
\]
Since $|R_{\tau L}|\le C(1+\tau L)$ with $C$ independent of $\tau$,
first letting $L\to\infty$ and then $\tau\downarrow0$ yields
$R_L=o(L)$.

\smallskip
\noindent\emph{The case $a_*>0$.}
Normalize $\phi_h(0)=0$. By maximality and \eqref{bc:st:speed},
$a_*x\le\phi_h(x)\le a_*x+o(L)$ uniformly on $[0,L]$.
Fix $0<\tau<1$ and put
\[
 T=\frac{(1-\tau)L}{1+a_*},\qquad L'=L-T=qL,\qquad
 q=\frac{a_*+\tau}{1+a_*}.
\]
Keep $\tau$ fixed as $L\to\infty$. Apply \eqref{bc:LS:frame} to
the boundary family $h$ on $[0,T]$. Since $\phi_h(0)=0$, the exact
normalization gives $V_h(0)=E_\Omega(p)=2\nu_\Omega(p)$. Consider
\[
 H(x,y)=h(x)-e^{y-L}V_h(x),\qquad K(x,y)=F(H(x,y)).
\]
On $Q([0,T],\sigma,R)^2$ put $b=\Re y-L+\phi_h(x)$.
Then $-L-O(1)\le b\le-\tau L+o(L)$ by the gradient bound.
Taylor's formula for the signed distance, positive inside, gives
\[
 d(H)=2e^b\cos(\Im y)+O(e^{2b+o(L)})\asymp e^b,
\]
since $(N_\Omega\circ h)V_h=e^{\phi_h}$ and $\cos\sigma>0$.
Thus $H,K$ satisfy \eqref{bc:LS:thin} and approach their respective
zero sets by \eqref{bc:LS:powers} and \eqref{bc:ls:correspondence}.
Indeed, $|H(x,y)-h(x)|\le e^{-\tau L+o(L)}$ uniformly on each
fixed product of rectangles, and the uniform form of
\eqref{bc:ls:correspondence} applies to $K=F\circ H$.

On the triangle $0\le x\le y\le T$, $H(0,y)=z_p(2e^{y-L})$.
For the other sides put
\[
 k_+(t)=K(t,t),\qquad k_-(t)=K(t,T),\qquad
 I_\pm=\int_0^T k_\pm^*\alpha_D .
\]
Thus $-\log s(k_\pm(0))$ equals $S_L,S_{L'}$, respectively.
At the common endpoint $b=T-L+\phi_h(T)=-\tau L+o(L)$, so
\eqref{bc:LS:powers} gives
\[
 S_*=-\log s(K(T,T))\le A\tau L+o(L).
\]
Applying \eqref{bc:st:two} to $k_+$ gives
$S_L\le(1-\tau)L+A\tau L+o(L)$. We orient the triangle by
traversing the diagonal first, then the top edge from right to
left, and finally the vertical edge downwards.
\begin{center}
\begingroup
\small
\setlength{\unitlength}{1pt}
\begin{picture}(292,127)
 \thicklines
 \put(117,18){\line(1,1){90}}
 \put(117,18){\vector(1,1){50}}
 \put(207,108){\line(-1,0){90}}
 \put(207,108){\vector(-1,0){50}}
 \put(117,108){\line(0,-1){90}}
 \put(117,108){\vector(0,-1){50}}
 \put(117,18){\circle*{3}}
 \put(117,108){\circle*{3}}
 \put(207,108){\circle*{3}}
 \put(111,10){\makebox(0,0)[r]{$(0,0)$}}
 \put(111,110){\makebox(0,0)[r]{$(0,T)$}}
 \put(213,110){\makebox(0,0)[l]{$(T,T)$}}
 \put(162,119){\makebox(0,0){$-I_-$}}
 \put(109,62){\makebox(0,0)[r]{$R_{L'}-R_L$}}
 \put(174,58){\makebox(0,0)[l]{$I_+$}}
\end{picture}
\par
\textit{The oriented edges and their integrals of $K^*\alpha_D$.}
\endgroup
\end{center}
By Stokes' theorem,
\begin{equation}\label{bc:st:stokes}
 I_+-I_-=R_L-R_{L'}+o(L).
\end{equation}
Indeed the descending side contributes $R_{L'}-R_L$, and by
\eqref{bc:LS:curv} the integral of $d(K^*\alpha_D)$ over the triangle
is $O(L^2e^{-c'L})$.

We claim $S_L>T+I_+$ for large $L$. Otherwise, pass to a sequence
on which $S_L\le T+I_+$. All families in the following argument
are defined along this sequence. For $k=k_+$ normalize $\phi_k(0)=0$.
Since $\phi_k(T)=I_+$, there is a first $t_*\in[0,T]$ with
$t_*+\phi_k(t_*)=S_L>0$. Use the column in \eqref{bc:LS:frame}
for this family on $[0,T]$, set $\eta=\tau/(2A)$ and put
\[
 \widetilde k(\zeta)=k(\zeta)-e^{\zeta-S_L-\eta L}V_k(\zeta).
\]
On $Q([0,t_*],\sigma,R)$ we have
$b=\Re\zeta+\phi_k(\zeta)-S_L-\eta L\le-\eta L+O(1)$ by the
choice of $t_*$ and the gradient bound. As above, \eqref{bc:LS:frame}
gives
\[
 s(\widetilde k)=s(k)+2e^b(\cos(\Im\zeta)+o(1))+O(e^{2b+o(L)}).
\]
For each fixed $\sigma,R$, the remainder is $o(e^b)$ since
$b\le-\eta L+O(1)$, and $\cos(\Im\zeta)\ge\cos\sigma>0$.
Consequently $s(\widetilde k)\asymp s(k)+e^b$ there. The lower
bound in \eqref{bc:LS:thin} follows from that for $k$ and the
upper bound from $e^b\le C e^{-\eta L}$. In particular
$\widetilde k$ takes values in $D$. Since
$|\widetilde k-k|\le e^{-\eta L+o(L)}$, it approaches $B_D$
uniformly on these rectangles. By \eqref{bc:LS:powers} and
\eqref{bc:ls:correspondence}, $\widetilde h=G\circ\widetilde k$
also satisfies \eqref{bc:LS:thin} and approaches $B_\Omega$
uniformly. Thus the two new families meet the hypotheses on
the possibly varying intervals $[0,t_*]$.
Since $|\widetilde k(0)-k(0)|\le s(k(0))e^{-\eta L+o(L)}$,
\eqref{bc:eq:discratio} for $G$ on the line disc through both points
in $B(k(0),s(k(0)))$ gives $d(\widetilde h(0))=e^{-L+o(L)}$
as $d(G(k(0)))=2e^{-L}$. At $t_*$ we have $b=-\eta L$, so
$d(\widetilde h(t_*))\ge c e^{-\tau L/2}$ by \eqref{bc:LS:powers}.
We may therefore apply \eqref{bc:st:two} to $\widetilde h$ along
this same sequence. With $\tau$ and $\eta$ fixed, this gives
\[
 (1-\tau/2)L\le(1+a_*)t_*+o(L)\le(1-\tau)L+o(L).
\]

Finally \eqref{bc:st:one} on the top side gives
$S_{L'}\le S_*+T+I_-+o(L)$. Subtracting this from the claim
and using \eqref{bc:st:stokes} gives
\[
 W_L\ge W_{qL}-A\tau L-o(L).
\]
The real variable $L$ runs through all sufficiently large values,
and $p$ is independent of $\tau$. Thus, for fixed $\tau$, the
finite number $w=\liminf_{L\to\infty}W_L/L$ satisfies
\[
 w\ge qw-A\tau,\qquad
 w\ge-\frac{A\tau(1+a_*)}{1-\tau}.
\]
Letting $\tau\downarrow0$ gives $w\ge0$. The preceding bound for
$S_L$ gives $\limsup_{L\to\infty}S_L/L\le 1+(A-1)\tau$ for
each $\tau$, hence $\limsup_{L\to\infty}S_L/L\le1$. It follows that
\[
 \limsup_{L\to\infty}\frac{R_L}{L}
 \le \limsup_{L\to\infty}\frac{S_L}{L}
     -\liminf_{L\to\infty}\frac{W_L}{L}\le1 .
\]

In both cases, for each $\epsilon>0$ we have
$P_F(z_p(2e^{-L}))\ge-(1+\epsilon)L-C$ for all sufficiently
large $L$. Setting $t=2e^{-L}$ and exponentiating proves the
asserted lower bound.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{bc:main2}]
If the zero sets were nonempty, choose $h$ and $p$ as in
Proposition~\ref{bc:prop:normal-lower}. Since $p\in B_\Omega$,
the trace of $m$ at $p$ vanishes by Sect.~\ref{bc:sec:sets}.
Proposition~\ref{bc:tr:prop} and Proposition~\ref{bc:prop:normal-lower}
would give, for $0<\epsilon<\sigma=\kappa/4$,
\[
 c_\epsilon t^{1+\epsilon}
 \le e^{P_F(p-t\nu_\Omega(p))}
 \le C t^{1+\sigma}.
\]
Dividing by $t^{1+\epsilon}$ and letting $t\downarrow0$ is
impossible. Both zero sets are therefore empty, and
Sect.~\ref{bc:sec:sets} gives the conclusion.
\end{proof}

\subsection*{An example on the worm domain}

We illustrate the distinction between the D'Angelo form on a
boundary annulus and the trace used in the proof. Consider a smooth
Diederich--Forn{\ae}ss worm~\cite{DFw77}, in the coordinates
of Christ~\cite{Ch96},
\[
 \mathcal W=\{(z,w)\in\mathbb C\times\mathbb C^*:
      r(z,w)=|z+e^{i\theta}|^2-1+\psi(\theta)<0\},
 \qquad \theta=\log|w|^2,
\]
where $\psi$ is chosen as in the worm construction and vanishes on
$[-\mu,\mu]$, $\mu>0$. Write
$\mathcal A=\{(0,w):|\log|w|^2|\le\mu\}\subset\partial\mathcal W$.
Let $\rho$ be signed distance, negative inside. Along $\mathcal A$
we have $|\nabla r|=2$, so $\rho/r$ extends smoothly with constant
value $1/2$ there. Differentiating in $w$ along the annulus gives
\[
 N=(e^{-i\theta}/2,0),\qquad E=(2e^{i\theta},0)^{\mathsf t},
 \qquad \rho_{w\bar z}=\frac{i e^{i\theta}}{2w}.
\]
Thus with our normalization
\[
 a|_{\mathcal A}=i\,\frac{dw}{w},\qquad
 \alpha|_{\mathcal A}=-2\,d\arg w,\qquad
 \int_{|w|=1}\alpha=-4\pi
\]
for counterclockwise orientation.

Take $F(z,w)=(z,e^{i\beta}w)$ with $\beta\in\mathbb R$. This
unitary automorphism preserves the distance and the form. At
$p\in\partial\mathcal W$ put $\nu=\nu(p)$ and $z_p(t)=p-t\nu$.
In the collar where the cutoff is one, the definition of $P_F$
and constancy of the normal along its segment give
\[
 P_F(z_p(t))=\int_t^{t+r_0}
       4\mathcal L_\rho(p-u\nu;\nu,\nu)\,du,\qquad
 V_F(z_p(t))=t\,e^{-P_F(z_p(t))}.
\]
For instance, at $p=(0,w)\in\mathcal A$ the integrand is
\[
 \frac{1+c^2u}{1-u-c^2u^2},\qquad c=2/|w|.
\]
Indeed in the orthonormal real tangent basis
$i\nu,(0,w/|w|),(0,iw/|w|)$ the tangential Hessian
$B=D^2\rho(p)|_{T_p\partial\mathcal W}$ equals
$\left(\begin{smallmatrix}1&c&0\\ c&0&0\\0&0&0\end{smallmatrix}\right)$
by differentiating $r$ twice and dividing by $2$.
Differentiating $\nabla\rho(p-u\nu(p))=\nu(p)$ tangentially
gives the parallel Hessian $B(I-uB)^{-1}$. Its first diagonal
entry is the integrand, since $D^2\rho$ annihilates $\nu$.

In particular $P_F=O(r_0)$ uniformly on the collar and
$V_F\asymp d$. For $Z=(z,w)$ in this collar we have
$G'(F(Z))E(F(Z))=E(Z)$, so $m_F^0=e^{P_F}$ there.
The same holds for the inverse.
Both zero sets are empty, so the definition of $a_*$ in the
contradiction argument is never invoked for these maps.

One can nevertheless compute the corresponding extremum on the
\emph{whole annulus}. Denote it by
\[
 a_{\mathcal A}=\sup_{h:S\to\mathcal A\ {\rm holomorphic}}
             \ \inf_{T>0}\frac1T\int_0^T h^*\alpha .
\]
Write $h=(0,e^g)$ using a holomorphic logarithm on the simply
connected strip $S$. Then $|\Re g|\le\mu/2$.
For nonconstant $g$ the function $i\pi g/\mu$ maps $S$ into
itself. Schwarz--Pick on $S$ gives $|g'(x)|\le\mu/\pi$ for
real $x$, since the hyperbolic density of $S$ is proportional
to $1/\cos(\Im\zeta)$. Hence the average is at most $2\mu/\pi$.
Equality holds for every $T>0$ for
$h(\zeta)=(0,\exp(-i\mu\zeta/\pi))$.
Thus $a_{\mathcal A}=2\mu/\pi$. This calculation concerns the
annulus independently of the zero sets of the traces.

\end{document}